\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,multirow}
\usepackage[a4paper,left=24mm,right=24mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,shapes.geometric}
\definecolor{internalred}{HTML}{A81824}
\definecolor{citeblue}{HTML}{003EA8}
\definecolor{linkgreen}{HTML}{00684A}
\usepackage[colorlinks=true,linkcolor=internalred,citecolor=citeblue,urlcolor=linkgreen,
            pdfusetitle,bookmarksdepth=2,bookmarksnumbered=true,pdflang={en}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist[enumerate]{leftmargin=7mm,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=6mm,itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}

\newcommand{\FF}{\mathbb{F}}

\newcommand{\Ql}{\QQ_\ell}

\newcommand{\Frob}{\mathrm{Frob}}

\newcommand{\Tr}{\mathrm{Tr}}

\newcommand{\lift}{\mathcal{A}_*}
\newcommand{\extlink}[2]{\href{#1}{#2}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}

\newcommand{\Zp}{\ZZ_p}

\newcommand{\Fq}{\FF_q}
\newcommand{\vp}{v_p}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\inter}{\operatorname{int}}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/hypothesis/begin}{\crefalias{theorem}{hypothesis}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}
\AddToHook{env/notation/begin}{\crefalias{theorem}{notation}}
\AddToHook{env/computation/begin}{\crefalias{theorem}{computation}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/question/begin}{\crefalias{theorem}{question}}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\Crefname{example}{Example}{Examples}
\crefname{notation}{Notation}{Notations}
\Crefname{notation}{Notation}{Notations}
\crefname{computation}{Computation}{Computations}
\Crefname{computation}{Computation}{Computations}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{question}{Question}{Questions}
\Crefname{question}{Question}{Questions}

\begin{document}

\title[Finite Cartier determinants]{Finite Cartier determinants and exact reconstruction of character sums}

\author{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}

\author{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\email{vedranmendusic@gmail.com}

\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Finite Cartier determinants and exact reconstruction of character sums}}
\dedicatory{Research manuscript}
\date{1 January 2027}
\begin{abstract}
For products of multiplicative characters on a torus we compute all
exterior coefficients of an auxiliary entire series modulo $p^N$ using
a cycle of finite rectangular matrices. Explicit degree and precision
bounds recover both reduced factors of the rational function of the
signed face sums, even when a zero and a pole have the same slope.
Separate pole orders on the divisors give smaller spaces. We prove
a criterion for simultaneous integral bases for translated subtori,
allowing nonreduced intersections. For a reciprocal double octic,
four positive levels, the boundary signs and a complementary trace
determine the integral degree-ten factor at every good prime $p\ge11$.
A separate first-level calculation gives its full Newton polygon at
the nonordinary prime $2693$ of a specified fibre.
\end{abstract}

\maketitle
\enlargethispage{4pt}
\tableofcontents

\section{Main results}\label{sec:main}

A trace computation modulo a power of $p$ loses precision under Newton recursion at indices divisible by $p$. We keep a closed-point product until the trace has been converted into a determinant. This permits a simultaneous bound for the exterior coefficients, with no division by the degree.
Our first example illustrates what a single level can detect. We then give a reconstruction theorem, a smaller calculation in that example and a criterion for reducing the size of the matrices using pole orders. The finite trace method goes back to Dwork and is implemented in \cite{digitHarvey,digitKyng}. Our filtration uses the Cartier expansions of \cite{BV1} and accounts for the smallest minor size that passes through all copies of a character orbit.

\subsection{Kummer characters and moving interior points}\label{ss:kummersetup}
Let $n\ge1$ and normalise $\vp(p)=1$.
Write $[x^v]f$ for coefficient extraction, $\operatorname{int}$ for ordinary interior and $\supp$ for the exponent support.
Fix any prime $p$, $a\ge1$, $Q=p^a$, $\mathcal O=\mathbf W(\FF_Q)$, the unramified ring of Witt vectors, and write
$\sigma$ for its automorphism lifting $x\mapsto x^p$. For each of finitely many factors choose a lattice
polytope $\Delta_j$ in $\RR^n$ and one of the following rules over $\mathcal O$:
\[
\begin{array}{c|l|l}
 &\text{support condition}&G_{j,s}\\ \hline
 \text{power}&\supp f_j\subseteq\Delta_j& f_j^{p^s-1}\\
 \text{sum}& f_j=1-\Lambda_j,\quad\{0\}\cup\supp\Lambda_j\subseteq\Delta_j
    &\displaystyle\sum_{b=0}^{p^s-1}\Lambda_j^b .
\end{array}
\]

Require $\sum_j\Delta_j$ to have dimension $n$. Use all faces of the chosen polytopes, including a full polytope even when the actual support is smaller. For a face $\tau_j$ write $(\bar f_j)_{\tau_j}$ for the sum of terms of the reduction with exponents on that face.
For each power factor choose $\theta_j\in(0,1]\cap\QQ$, and set $\theta_j=1$ for
each sum factor. Choose $\beta\in[0,1)^n\cap\QQ^n$. All denominators must divide $Q-1$.
Let $b$ be the orbit length of $(\theta,\beta)$ modulo one under multiplication by $p$.
Thus $b\mid a$. Write $\theta_{j,c}$ and $\beta_c$ for the representatives in the same
intervals of $p^{-c}\theta_j$ and $p^{-c}\beta$ modulo one, with inverse powers taken on
the subgroup of denominator dividing $Q-1$. Put
\[
 \mathcal P_c=\sum_j\theta_{j,c}\Delta_j,\qquad
 J_c=\inter(\mathcal P_c)\cap(\beta_c+\ZZ^n),\quad
 g_c=\#J_c,\quad D=\sum_{c=0}^{b-1}g_c,\quad B=(a/b)D.
\]
The weighted polytope $\mathcal P_c$ belongs to copy $c$, whereas $\Delta_j$ belongs to factor $j$. The $J_c$ need not have the same size. Define
\[
 \begin{aligned}
 G_{c,s}&=\prod_{j\ {\rm power}} f_j^{\,p^s\theta_{j,c+s}-\theta_{j,c}}
           \prod_{j\ {\rm sum}}\bigg(\sum_{i=0}^{p^s-1}\Lambda_j^i\bigg),\\
 \gamma_{c,s}&=\big([x^{p^s u-v}]G_{c,s}\big)_{u\in J_{c+s},\,v\in J_c},\\
 \boldsymbol\Gamma(z)&=\sum_{s\ge0}\boldsymbol\gamma_s z^s,\qquad
 (\boldsymbol\gamma_s)_{c+s,c}=\sigma^c\gamma_{c,s}
             \qquad (c\in\ZZ/a).
 \end{aligned}
\]
All other blocks vanish. The exponents of the $f_j$ are nonnegative integers, and
$p^su-v$ is integral. A common exposing form for a nonempty face $\tau$ of
$\mathcal P_0$ gives faces $\tau_j$ of the $\Delta_j$. Since every weight is positive,
these faces depend only on $\tau$. For $q=Q^r$ write $[y]$ for the Teichm\"uller lift
of $y\in\FF_q$, with $[0]=0$, and define
\begin{equation}\label{eq:kummer-count}
 C_r=\sum_{\varnothing\ne\tau\le\mathcal P_0}(-1)^{\dim\tau}
 \sum_{x\in(\FF_q^\times)^n}
 [x]^{-(q-1)\beta}\prod_j
 [(\bar f_j)_{\tau_j}(x)]^{(q-1)\theta_j}.
\end{equation}

Here $c$ is an index modulo $a$. All slopes of reciprocal factors $1-\alpha T$
are normalised as $\vp(\alpha)/a$. We use the determinant one on zero-dimensional spaces.
\subsection{The reciprocal four-row family}\label{ss:thmE}
The application concerns the family of~\cite{SL8,SL9,SL10}. Fix ordered pairs of nonzero rational numbers
$(a_i,b_i)$, $1\le i\le4$, with $a_i\ne b_i$, $\mathfrak{a}_i=a_ib_i$, $\prod_i\mathfrak{a}_i=1$ and $\prod_is_i\ne1$ for every choice
$s_i\in\{a_i,b_i\}$.
Here $\Frob_p$ denotes geometric Frobenius. In degree three on the
smooth product cover, take the subspace on which each of the four
deck sign changes acts by $-1$. Write $W$ and $V^+$ for the minus
and plus eigenspaces of lifted inversion on this subspace, with
the product of the four chosen square roots of $\mathfrak a_i$
equal to one. Their ranks are ten and two by
\cite[Theorem~3.1]{SL10} and comparison, as detailed in
\cref{ss:inputs}. We use their $\ell$-adic realisations,
$\ell\ne p$, for Frobenius traces.
Call an odd prime $p$ \emph{good} if $a_i,b_i,a_i-b_i$ are $p$-adic units
and $\prod_is_i\not\equiv1$ modulo $p$ for all choices. The good model is the one of~\cite{SL9,SL10}. For a good prime let $w_r=\Tr(\Frob_p^r\mid W)\in\ZZ$ and
$\det(1-t\,\Frob_p\mid W)=\sum_{i=0}^{10}c_it^i\in\ZZ[t]$.

The numerical examples use
$\lift=((1,2),(1,-9),(1,\tfrac79),(\tfrac17,-\tfrac12))$.
Write $u_r=\Tr(\Frob_p^r\mid V^+)$ for the complementary traces.
See \cref{ss:inputs} for its definition by point counting.
\subsection{Reading the next slope from a small matrix}\label{ss:digitstatement}
In this subsection the letters $a,B$ denote the complementary trace divided by $p$
and a matrix, respectively. They are local to the four-row calculation.
We begin at slope one. With the four rows just defined, write
$P_p(T)=\sum_{i=0}^{10} c_iT^i$. For good $p\ge11$ denote the factor from the complementary plane by
\[
 U_p(T)=1-u_1T+p^3T^2,\qquad a=u_1/p\in\ZZ .
\]
Work on the torus with character lattice $M=\ZZ^4/\ZZ(1,1,1,1)$ and put
$f=\prod_{j=1}^4(1-a_jz_j)(1-b_jz_j)$, $m=(p-1)/2$. Write every element
of $M$ with minimal coordinate zero. Let $\mathcal S$ consist of the $65$
such vectors having maximum at most two. Form the column $e$, row $r$ and matrix $H$
\[
 e_u=[z^u]f,\qquad r_v=[z^{-v}]f^{m-1},\qquad
 H_{uv}=[z^{pu-v}]f^{m-1+p},\qquad u,v\in\mathcal S.
\]
All coefficient operations are in the group ring of $M$.

\begin{maintheorem}[The first five normalised digits]\label{thm:digit}
For good $p\ge11$, define $B=(er-H)/(2p)$ and
$J(Z)=-Zr\,\operatorname{adj}(1-ZB)e$. The matrix $B$ is integral over $\Zp$,
and in $\FF_p[Z]/(Z^6)$ one has
\[
 \boxed{\quad
 \sum_{i=1}^5 \frac{c_i}{p^{i-1}} Z^i
 =\frac{J(Z)}{(1-aZ)(1+c_1 Z)^3} .\quad}
\]
In the denominator $c_1$ may be obtained as $[Z]J\bmod p$. For the specified
fibre $\lift$ at $p=2693$, the five residues in increasing order are
\[
 (0,172,2015,2603,695).
\]
The complete list of slopes of $W$ at this prime is
\[
 \boxed{\quad \tfrac12,\tfrac12,\ 1,1,1,\ 2,2,2,\ \tfrac52,\tfrac52 .\quad}
\]
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{sec:digits}.\par
The proof in \cref{sec:digits} first treats an arbitrary Laurent polynomial,
an arbitrary positive character exponent at most $p-1$, and successive levels
of precision. Only the evaluation of the faces and the identification of
the two middle factors are specific to the application.

\subsection{Exterior coefficients in all degrees}\label{ss:alllevels}
For the Kummer data of \cref{ss:kummersetup} put
\[
 R(T)=\exp\left(-\sum_{r\ge1}C_r T^r/r\right),\qquad
 \mathcal E_Q(T)=\exp\left(-\sum_{r\ge1}\frac{C_r}{(1-Q^r)^n}\frac{T^r}r\right).
\]
Use $f_i=1-\Lambda_i$ for sum factors. Write
\[
 g_{c,l}=\#\left(\inter\left(\sum_i (\theta_{i,c}+l)\Delta_i\right)
                   \cap(\beta_c+\ZZ^n)\right),\qquad l\ge0.
\]
In particular $g_{c,0}=g_c$. Here $c$ runs over $\ZZ/a$.
The following statement gives the first part of an all-precision calculation.

\begin{maintheorem}[Exterior coefficients and integral slopes]\label{thm:highmain}
Let $m_\lambda$ denote the number of reciprocal zeros of $R$ of slope $\lambda$, counted with multiplicity, minus the corresponding number of reciprocal poles. For every prime $p$ and all the character data, $\mathcal E_Q$ is an entire
$p$-adic series with integral coefficients. Its coefficients in \emph{all}
degrees, simultaneously modulo any $p^N$, are obtained by a finite product
of rectangular matrices as in \cref{thm:allorders}.

Suppose the factors have a common weight $\theta$, so they may be
combined into one Laurent polynomial. For $0\le j\le p-2$, set
\[
 B_j=\sum_{c=0}^{a-1}\sum_{l=0}^{j-1}g_{c,l}.
\]
Then $p^{B_j}\mathcal E_Q(Z/Q^j)$ has integral coefficients. Its reduction
modulo $p$ is a polynomial of degree at most $\min_c g_{c,j}$, computed
using just the levels through $j$. For $j=1$ and $p$ odd this reduction is
nonzero precisely when equality holds in the sum bound $\sum_{\lambda<1}m_\lambda(1-\lambda)\le D/b$, proved in \cref{cor:r5slope}.
In that case its degree minus its order at zero equals the signed multiplicity
of slope one in $R$ plus $n$ times the multiplicity of slope zero in $R$.
Here poles have negative multiplicity and all slopes are normalised by $a$.
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{thm:allorders,cor:r5all,cor:r5slope}.\par
For the prime-field character of \cref{sec:digits} with $p$ odd and
$g_0=1$ the first-level determinant thus controls every coefficient of
degree $k\ge1$ modulo $p^k$, including $k\ge p$. See
\cref{cor:r5all,cor:r5slope} for the formulas.

A second consequence concerns exact recovery, even when the first
reduction vanishes. For $c$ modulo $a$ put $d_c=\min_i(p\theta_{i,c+1}-\theta_{i,c})$,
$w_c(l)=l-\lceil(l-d_c)/p\rceil$ and $g_{c,-1}=0$. Form a nondecreasing
list containing $g_{c,l}-g_{c,l-1}$ copies of $w_c(l)$ for each $l\ge0$.
Let $\rho_c(k)$ be the sum of its first $k$ entries, with $\rho_c(0)=0$, and set
\[
 M=\max\{k\ge0:\ \textstyle\sum_c\rho_c(k)\le an k\},
 \qquad H=2^{n-1}M .
\]
These are finite and computed from the shifted interior counts and
the characters alone. We assume $n\ge1$.

\begin{maintheorem}[Reconstruction of the rational function]\label{thm:recovery}
The reduced numerator and denominator of $R$, normalised at zero,
each have degree at most $H$. The signed multiplicities of all their
slopes are determined by $\mathcal E_Q\bmod p^{anM+1}$.
In fact both polynomials are determined exactly by one finite
determinant to the precision of \cref{eq:liftbound}. Thus zeros
and poles can be separated even at equal slope. These assertions
require neither a common character nor equality in a slope bound.
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{ss:recovery}.\par
The precision for exact recovery can be expensive. It is a sufficient
bound. See \cref{ss:recovery} for the two distinct procedures.

\subsection{Exact local factors from four positive levels}
The rank and weight data of \cref{thm:digit} give a considerably
smaller determinant for the reciprocal double octic. Let $\eta_p$ be the quadratic character of $\FF_p^\times$.
Use $M,f,m$ of \cref{ss:digitstatement} and write $f_p=f(z^p)$.
Let $V_4$ be spanned over $\Zp$ by $z^u$ for $u$ in the interior of
$\tfrac92\Delta(f)$, with $\Delta(f)$ the convex hull of the support in
$M\otimes\RR$. In fact this polytope is the projection of $[0,2]^4$
because the Newton polytope of a product is the Minkowski sum
of the factor polytopes. For a linear form generic on the lattice
supports, the unique leading terms multiply without cancellation,
which proves the assertion by continuity of the support functions.
Define $\mathcal C_p(z^u)=z^{u/p}$ for $u\in pM$ and zero otherwise. On $V_4$ put
\[
 A_4(v)=\mathcal C_p\left(v f^{m-4}
 \sum_{j=0}^4\binom{-1/2}{j}(f^p-f_p)^j f_p^{4-j}\right).
\]

\begin{maintheorem}[Four-level recovery]\label{thm:r5bfour}
For every good prime $p\ge11$, the data
\[
 \left( p^{1-k}[T^k]\det(1-TA_4)\bmod p^4 \right)_{1\le k\le5},
 \quad u_1,\quad (\eta_p(a_i b_i))_{1\le i\le4}
\]
determine the entire polynomial $P_p$ of degree ten over $\ZZ$.
This matrix $A_4$, a specialisation of the operators in \cref{sec:digits}, has size $2465$.
Apart from diagonal sums, it suffices to use rectangular blocks
indexed by $0\le i,j\le4$, $i+j\le5$, with respective dimensions
$d_i,d_j$, where $d_i=(2i+1)^4-(2i)^4$.
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{thm:fourlevels}.\par

For general character sums,
\cref{thm:r5btrace,cor:r5buniform} give a successive lifting method.
Using all conjugate places above $p$, the matrix dimensions per copy
are bounded in terms of the support polytopes and the extension degree
alone, even with variable character order.

\subsection{Different pole orders on the factors}\label{ss:polesstatement}
A common level allows a large pole on \emph{every} divisor at once.
For a product it can be more efficient to charge each pole separately.
Use \cref{ss:alllevels}, with $m$ factors and no $\bar f_i$ identically
zero. Take Laurent polynomial lifts over $\mathcal O=\mathbf W(\FF_Q)$, for
instance by lifting coefficients multiplicatively. Write
$f_{i,c}=\sigma^cf_i$ and $K=\operatorname{Frac}(\mathcal O)$.
For a vector $\mathbf l\in\ZZ_{\ge0}^m$, let $B_{c,\mathbf l}$ be the
$\mathcal O$-span of the fractions
\[
 \frac{x^v}{\prod_i f_{i,c}^{l_i}},\qquad
 v\in\inter\left(\sum_i(\theta_{i,c}+l_i)\Delta_i\right)
                  \cap(\beta_c+\ZZ^n).
\]
These are ordinary rational functions after removing the common shift
$x^{\beta_c}$. For odd $p$ define
\[
 \omega_p(b)=\min_{r\ge b}\{r-\vp(r!)\},\qquad
 W(\mathbf l)=\sum_i\omega_p(l_i),\qquad
 r_{c,s}=\dim_K\sum_{W(\mathbf l)\le s} K B_{c,\mathbf l}.
\]
Put $r_{c,-1}=0$. Let $\eta_c(k)$ sum the first $k$ entries in the
increasing list with $s$ repeated $r_{c,s}-r_{c,s-1}$ times.
Here $\eta_c(0)=0$. For a cyclic list of transition matrices $M_c$ the
cyclic determinant is $\det(1-T M_{a-1}\cdots M_0)$. A simultaneous basis at
copy $c$ is a family of vectors with multi-index labels $\mathbf l$ such
that the vectors with $\mathbf l\le\mathbf b$ componentwise form an integral
basis of $B_{c,\mathbf b}$ for every $\mathbf b$. For $0\le s\le p-2$ the test $W(\mathbf l)\le s$
is simply $\sum_i l_i\le s$.

\begin{maintheorem}[Separate pole orders]\label{thm:poles}
For odd $p$, arbitrary Kummer characters and any integers $s_c\ge0$,
$N\ge1$, there are integral matrices of sizes
$r_{c+1,s_{c+1}}\times r_{c,s_c}$ with cyclic determinant $D(T)$
satisfying, for all $k\ge1$,
\begin{align}
 \vp([T^k]\mathcal E_Q)&\ge\sum_c\eta_c(k),\label{eq:sepval}\\
 \vp([T^k](\mathcal E_Q-D))&\ge
 \min\left\{N,\ \min_c\left(s_c+1+\eta_c(k-1)+
                         \sum_{u\ne c}\eta_u(k)\right)\right\}.
 \label{eq:seperr}
\end{align}
For every integer $j\ge0$, with $B^*_j=\sum_c\sum_{h=0}^{j-1}r_{c,h}$,
the series $p^{B^*_j}\mathcal E_Q(Z/Q^j)$ is integral and reduces modulo
$p$ to a polynomial of degree at most $\min_c r_{c,j}$. The equality and
width criteria at $j=1$ in \cref{thm:highmain} hold for these mixed
characters too.

At $p=2$ the determinant, precision and integral rescaling statements
hold with $W(\mathbf l)=\lfloor(\sum_i l_i)/3\rfloor$. For this choice of cost the equality and width
assertions are restricted to odd primes. A different scaling removes
this restriction in \cref{thm:allcost}.
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{sec:poles}.\par

The construction may use larger auxiliary spaces. A simultaneous basis
eliminates those spaces and the cap $N$. For the four quadratic rows
with distinct branch points and no common intersection on the torus,
the first two sizes of particular interest are $r_{0,1}=9$ and
$r_{0,4}=305$ for $p\ge11$. The latter gives the exact recovery of
\cref{thm:r5bfour} by a different matrix. See
\cref{sec:poles,cor:smallfour} for the proof, a version in characteristic
two and the rank formula for arbitrary row length.

\subsection{Arrangements of translated subtori}\label{ss:toricarr}
The simultaneous basis has a geometric description on a much larger
class of tori. In the lattice $M=\ZZ^n$ take nonzero vectors $a_i$
spanning $M_{\QQ}$, not necessarily primitive. Suppose
\[
 \Delta_i=[0,D_i a_i],\qquad
 f_{i,c}=\prod_{\lambda\in L_{i,c}}(1-\lambda x^{a_i}),
 \qquad \#L_{i,c}=D_i\ge1.
\]
Units multiplying whole factors make no difference to the spaces.
The character shifts are arbitrary. For each linearly independent
subset $S$ of the indices, set
\[
 M_S=M\cap\operatorname{span}_{\QQ}\{a_i:i\in S\},\quad
 \mu_S=[M_S:\textstyle\sum_{i\in S}\ZZ a_i],\quad
 \pi_S:M\longrightarrow M/M_S .
\]
Use $\mu_\varnothing=1$. Write $Z_c=\sum_i\theta_{i,c}\Delta_i$, and
let $q_c(S)$ count the points of $\pi_S(\beta_c)+M/M_S$ in the relative
interior of $\pi_S Z_c$. A zero-dimensional projection contributes one.

\begin{maintheorem}[Ranks on a toric arrangement]\label{thm:arrangement}
Suppose all $\mu_S$ are prime to $p$ and, on the geometric special
fibre, parameters are nonzero and distinct within each row, and no
equations $1-\lambda_i x^{a_i}=0$ with dependent indices have a common
solution. There is a simultaneous basis after unramified extension.
With the costs of \cref{thm:poles} or \cref{prop:directpoles},
\begin{equation}\label{eq:arrank}
 r_{c,s}=\sum_{S\ {\rm independent}}
    q_c(S)\,\mu_S\left(\prod_{i\in S}D_i\right)
    \#\{\mathbf l:\operatorname{supp}(\mathbf l)=S,\ W_c(\mathbf l)\le s\}.
\end{equation}
Here $W_c$ denotes the chosen cost. For the cost of \cref{thm:poles},
the rank formula still holds for generic lifts of the parameters
even if these special-fibre conditions fail, provided the factors
split as displayed over characteristic zero and the generic fibre
has distinct parameters and no dependent intersections.
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{sec:poles}.\par

\subsection{A uniform cost and an exact intersection criterion}
The factorial estimate of \cref{thm:poles} discards the distribution
of the carries in a character orbit. Keeping track of the carries
gives a stronger bound, particularly at two. For every prime put
\begin{equation}\label{eq:allcost}
 \kappa_p(b)=b-\lfloor b/p\rfloor,\qquad
 W^*(\mathbf b)=\sum_i \kappa_p(b_i).
\end{equation}
Use $W^*$ in the definitions of $r_{c,s},\eta_c(k),B_j^*$ in
\cref{ss:polesstatement}.

\begin{maintheorem}[Pole costs at every prime]\label{thm:allcost}
In the setting of \cref{ss:polesstatement} the determinant, precision
and rescaling assertions of \cref{thm:poles}, including
\eqref{eq:sepval} and~\eqref{eq:seperr}, hold with $W^*$ for every $p$ and every
mixed character. In particular $r_{c,0}=g_c$ and both the equality
criterion and the width formula of \cref{cor:r5slope} hold also at
$p=2$. The matrices can be chosen to satisfy \eqref{eq:seperr}
without the cap $N$. Simultaneous bases allow their direct computation
without auxiliary large boxes. The one-factor cost is maximal under
pointwise domination among uniform costs obtained by termwise scalar
rescaling as specified in \cref{prop:optimalcost}.
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{sec:sharp}.\par

In \cref{ss:toricarr} keep the directions, segments and shifts, and
allow $f_{i,c}=F_{i,c}(x^{a_i})$ with $F_{i,c}\in\mathcal O[Y]$ of
degree $D_i$, with leading and constant coefficients units.

\begin{maintheorem}[A criterion for simultaneous bases]\label{thm:nilarr}
The boxes at copy $c$ admit a simultaneous integral basis if and only
if no linearly dependent subfamily of the equations $\bar f_{i,c}=0$
has a common point in the geometric special-fibre torus. In this case
\eqref{eq:arrank} holds also for $W^*$. Repeated roots, arbitrary
indices $\mu_S$ and nonsplit polynomials are allowed, and the basis
is defined over $\mathcal O$. For the rank formula alone it suffices
that the same incidence condition hold on the geometric generic fibre.
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{sec:sharp}.\par

The proofs in \cref{sec:sharp} use two distinct constructions. A change
in the scaling of high poles controls the error of the finite Cartier
operator even at two. A calculation in a quotient ring retains the
lengths of nonreduced intersections without choosing individual roots.

\subsection{Rational slopes and divisibility of the counts}
The same matrix minor size occurs at each step of a cycle.
Keeping that size fixed across all copies can give more precision
than estimating their contributions separately. Put
\[
 \mathcal S(k)=\sum_c\eta_c(k),\quad
 \xi_k=\mathcal S(k)-\mathcal S(k-1)\ (k\ge1),\qquad
 B(x)=\max_{k\ge0}\{axk-\mathcal S(k)\}.
\]
For $x\in\QQ_{\ge0}$ let $d_-(x)$ and $d_+(x)$ count the $\xi_k$
strictly below and at most $ax$, respectively. Write $m_\nu$ for
the signed multiplicity in $R$ at normalised slope $\nu$, with
poles counted negatively and $m_\nu=0$ for $\nu<0$. Set
\[
 e_\nu=\sum_{0\le h\le\nu}\binom{n+h-1}{h}m_{\nu-h}
\]
where $h$ is integral. Rational powers of $p$ use consistent choices
in a finite extension for each fixed $x$.

\begin{maintheorem}[The common minor size]\label{thm:commonminor}
For every rational $x\ge0$ the series
$p^{B(x)}\mathcal E_Q(p^{-ax}Z)$ is integral and its reduction
modulo the maximal ideal is supported in degrees
$[d_-(x),d_+(x)]$. One has $e_\nu\ge0$ and
\begin{equation}\label{eq:rationalwidth}
 a\sum_{\nu<x}e_\nu(x-\nu)\le B(x).
\end{equation}
Equality holds precisely when the reduction is nonzero. Its order
in that case is $\sum_{\nu<x} e_\nu$ and its degree exceeds its
order by $e_x$. The reduction can be computed by finite matrices
as in \cref{sec:rationalslope}. At integral $j$ one has $B(j)\le B_j^*$.

In particular, put $h_c=\min\{W^*(\mathbf l):B_{c,\mathbf l}\ne0\}$
and $h=\sum_c h_c$. Every reciprocal zero and pole of $R$ has
normalised slope at least $h/a$, and the face counts satisfy
$\vp(C_r)\ge rh$ for all $r\ge1$.
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{sec:rationalslope}.\par

The last bound is attained for every extension degree in
\cref{cor:hermitian} below. It applies to the alternating
character sums \eqref{eq:kummer-count} with all their face terms.

\section{Proof strategy and dependencies}\label{sec:method}

\Cref{ss:inputs} supplies the geometric data. The argument in \cref{sec:digits}
lowers the precision cost of each exterior coefficient. In \cref{sec:higher}
a closed-point approximation allows all degrees and all primes.
The exact reconstruction in \cref{ss:recovery} uses the integrality of
Frobenius eigenvalues and a bound for their complex conjugates.
\Cref{sec:poles,sec:sharp} refine the matrix sizes. A common character
is needed only in the assertions explicitly imposing that condition.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,block/.style={draw=black!65,rounded corners=2pt,align=center,font=\footnotesize,text width=32mm,minimum height=10mm,inner sep=2pt},flowarrow/.style={-{Stealth[length=1.6mm]},draw=black!75}]
\node[block,fill=white] (n0) at (0.0,0.0) {Closed orbits\\and torus averages};
\node[block,fill=white] (n1) at (4.28,0.0) {Compatible bases\\on shifted interiors};
\node[block,fill=white] (n2) at (8.56,0.0) {Exterior powers\\around a cycle};
\node[block,fill=black!5] (n3) at (0.0,-1.8) {Integral limit\\\eqref{eq:r5first}};
\node[block,fill=black!5] (n4) at (4.28,-1.8) {Precision\\\cref{thm:allorders}};
\node[block,fill=black!5] (n5) at (8.56,-1.8) {Integral slopes\\\cref{cor:r5all}};
\node[block,fill=black!5] (n6) at (0.0,-3.6) {Four-row trace\\\eqref{eq:interiorfour}};
\node[block,fill=black!5] (n7) at (4.28,-3.6) {Polynomial identity\\\cref{cor:r5collapse}};
\node[block,fill=black!5] (n8) at (8.56,-3.6) {Width at one\\\cref{cor:r5slope}};
\draw[flowarrow] (n0) -- (n3);
\draw[flowarrow] (n1) -- (n4);
\draw[flowarrow] (n2) -- (n4);
\draw[flowarrow] (n3) -- (n4);
\draw[flowarrow] (n4) -- (n5);
\draw[flowarrow] (n5) -- (n8);
\draw[flowarrow] (n5) -- (n7);
\draw[flowarrow] (n6) -- (n7);
\end{tikzpicture}
\caption{The passage from finite blocks to all degrees. The four-row input is used only for the indicated application.}\label{fig:r5second}
\end{figure}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.95cm,y=-1.75cm,>={Stealth[length=1.9mm]},
 cell/.style={draw,rounded corners=2pt,align=center,text width=40mm,
 minimum height=11mm,inner sep=3pt,font=\scriptsize},
 ext/.style={cell,draw=citeblue,dashed},major/.style={cell,very thick,fill=black!5}]
\node[ext] (n0) at (0,0) {Geometric trace formulas\\\cite{SL8,SL9,SL10}};
\node[ext] (n1) at (1,0) {Trace and integrality\\\cite{KummerTrace,R5DE}};
\node[cell] (n2) at (2,0) {Closed points\\\eqref{eq:r5first}};
\node[cell] (n3) at (0,1) {Boundary correction\\\eqref{eq:interiorfour}};
\node[major] (n4) at (1,1) {Exact recovery\\\cref{thm:recovery}};
\node[cell] (n5) at (2,1) {Exterior precision\\\cref{thm:allorders}};
\node[major] (n6) at (0,2) {First digits\\\cref{thm:digit}};
\node[major] (n7) at (1,2) {Four levels\\\cref{thm:r5bfour}};
\node[major] (n8) at (2,2) {Separate poles\\\cref{thm:poles}};
\draw[->] (n0) -- (n3);
\draw[->] (n1) -- (n4);
\draw[->] (n2) -- (n5);
\draw[->] (n5) -- (n4);
\draw[->] (n3) -- (n6);
\draw[->] (n3) -- (n7);
\draw[->] (n5) -- (n7);
\draw[->] (n5) -- (n8);
\end{tikzpicture}
\caption{The dashed boxes are external inputs. The closed-point limit in the proof of exterior precision is also the starting point for separate pole orders.}
\end{figure}
\section{Rationality and the geometric input}\label{sec:kummer}
\subsection{Rationality of the signed face series}
We give details since replacing signed point counts by multiplicative character
sums changes the coefficient field. Choose a common denominator $d\mid Q-1$.
On the open subset of the split torus where all face polynomials are nonzero,
take the invertible function
\[
 H_\tau=x^{-d\beta}\prod_j(\bar f_j)_{\tau_j}^{d\theta_j}.
\]
An empty open contributes zero. The finite \'etale cover $y^d=H_\tau$ has
constant group $\mu_d$. At a rational point over $\FF_q$, the $q$-power action
on a root multiplies it by $H_\tau(x)^{(q-1)/d}\in\mu_d$. Take the character
summand of the direct image of the constant sheaf giving this eigenvalue under
the chosen identification of $\mu_d$ with roots of unity in characteristic zero.
Indeed on functions on the roots the pullback by the power map sends the function
$y\mapsto\chi(y/y_0)$ to its multiple by $\chi(H_\tau(x)^{(q-1)/d})$ for a fixed
root $y_0$. The character is chosen to match the Teichm\"uller identification.
This yields exactly the summand of \eqref{eq:kummer-count}. The
Grothendieck trace formula \cite[Tag 03UY, Theorem 64.20.2]{KummerTrace}
applies to these sheaves with auxiliary prime $\ell\ne p$ containing the required
roots in $\Ql$ (one can take $\ell\equiv1\bmod d$). It gives rationality of
$\exp(-\sum_{r\ge1} C_rT^r/r)$ over the auxiliary local field.

The series has coefficients in the cyclotomic field of $d$-th roots by its
definition. A rational series over an extension of that field is rational over
the field itself. In fact its shifted coefficient sequences span a finite-dimensional
space over the extension, and the rank of their matrix, detected by finite
minors, is unchanged over the original field. The resulting linear recurrence
proves the assertion. The closed point Euler products of the character summands
have roots of unity as local eigenvalues. Hence both the series and its inverse
have integral coefficients in the chosen $p$-adic embedding. They converge for
$|T|<1$, so after cancellation all reciprocal roots and poles are integral.
Moreover the values of \eqref{eq:kummer-count} lie in $\mathcal O_b:=\mathbf W(\FF_{p^b})$, since the Teichm\"uller characters take values in the group of roots of unity of order dividing $p^b-1$.
\subsection{Input from the geometry of the double octic}\label{ss:inputs}
The notation is that of \cref{ss:thmE}. Let $p$ be a good prime, $q=p^r$, let $\eta_q$ be the quadratic
character of $\Fq^\times$ extended by $\eta_q(0)=0$, and put
\begin{equation}\label{eq:Tq}
 f_i(z)=(1-a_iz)(1-b_iz),\qquad \varepsilon_i=\eta_q(\mathfrak{a}_i),\qquad
 T_q=\sum_{\substack{z\in(\Fq^\times)^4\\ z_1z_2z_3z_4=1}}\ \prod_{i=1}^4\eta_q\bigl(f_i(z_i)\bigr),
\end{equation}
with $e_1,e_2,e_3$ the elementary symmetric functions of $\varepsilon_1,\dots,\varepsilon_4$ and
\begin{equation}\label{eq:Cq}
 \widetilde C_q=T_q+e_1+(q+1)\,e_2+e_3 .
\end{equation}
Since $\eta_q(\mathfrak{a}_i)=\eta_p(\mathfrak{a}_i)^r$, the signs $\varepsilon_i$ depend on $r$ only through its parity.

\begin{proposition}[Geometric input]\label{prop:inputs}
Let $p$ be a good prime of the reciprocal four-row family.
\begin{enumerate}
\item The polynomial $P_p(t)=\det(1-t\,\Frob_p\mid W)$ has integer coefficients and degree ten, its reciprocal
 roots have complex absolute value $p^{3/2}$, and they are permuted by $\omega\mapsto p^3/\omega$.
\item There are two algebraic integers $\nu_1,\nu_2$ of valuation at least one such that, for every $r\ge1$,
 \begin{equation}\label{eq:traceW}
  \Tr(\Frob_p^r\mid W)=-\widetilde C_q-u_r,\qquad u_r=\nu_1^r+\nu_2^r\in p^r\ZZ,\qquad q=p^r.
 \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Here is an argument avoiding the twisted trace formula. The geometric inputs are the smooth proper
cover and concentration of the middle character in degree three
\cite[Proposition~4.2]{SL8}, the untwisted trace $-\widetilde C_q$ on that character
\cite[Proposition~7.1]{SL9}, and the inversion splitting and Hodge numbers
\cite[Section~3 and Theorem~3.1]{SL10}. On the good base the two projectors are the character projector
times $(1\pm\iota^*)/2$. They descend because changing the lift of inversion with product of the square
roots fixed changes it by a deck transformation acting trivially on the character. They are self-adjoint
for the cup product. To make the comparison precise, take a finite unramified extension
over which the four unit square roots are defined. On the product
cover the lifted inversion and the sign maps extend on the smooth
model by the invariant subdivision and normalisation
\cite[\S3]{SL10}. Averaging the graphs of the lifts over the
conjugates gives a rational correspondence over the base, since
their compositions with the character projector are identical.
The degree concentration and ranks computed over $\mathbb C$
therefore pass first to the generic fibre by Betti--\'etale
comparison, and then to the special fibre by smooth proper base
change, compatibly with both projectors. The Hodge numbers of $W$, in increasing filtration index, are
$(1,4,4,1)$, obtained by substituting $d=4$ in
\cite[Theorem~3.1]{SL10}. The plus part $V^+$ has rank two and Hodge types
$(1,2),(2,1)$.

For either projector the traces of powers of Frobenius on the summand are rational by the intersection
formula for correspondences, since all other degrees vanish. Thus the Frobenius polynomials are rational
by Newton identities. Their reciprocal roots are algebraic
integers of complex absolute value $p^{3/2}$ by
\cite[Th\'eor\`eme~1.6]{DelignePurity}. Thus the rational
coefficients are integers.
The cup product restricts perfectly to each summand with multiplier $p^3$, giving the claimed symmetry.
These trace polynomials also agree with the crystalline ones: using the algebraic degree projectors of
Katz and Messing~\cite{KatzMessing} reduces the comparison of each trace to the same intersection number.
The crystalline comparison theorem~\cite{Tsuji} applies at good reduction and respects the projectors.
In particular the filtered Frobenius module of $V^+$ has its entire space in filtration one.
For any nonzero Frobenius-stable subspace $D'$ with the induced
filtration, weak admissibility \cite[\S5.5.3(i)]{FontaineWA} gives
$t_N(D')\ge t_H(D')\ge\dim D'$, where $t_N$ is the determinant valuation and $t_H$ the sum of filtration
indices. A slope subspace of slope less than one would violate this inequality. Taking $\nu_1,\nu_2$ to
be the two eigenvalues on $V^+$ proves~\eqref{eq:traceW}.
\end{proof}

\paragraph{Recovering the complementary trace.}
We spell out the fixed-point computation behind the numerical identification of the plane. On the product-one torus take the cover
$y_i^2=f_i(z_i)$ with sign group $\Gamma_0=\{\pm1\}^4$,
product character $\chi$ and projector
$e_\chi=2^{-4}\sum_{\sigma\in\Gamma_0}\chi(\sigma)\sigma^*$.
Choose $\gamma_i^2=\mathfrak{a}_i$, $\prod_i\gamma_i=1$. The lifted inversion
$\iota$ takes $(z_i,y_i)$ to $(1/(\mathfrak{a}_i z_i),y_i/(\gamma_i z_i))$.
Write $D_q$ for the sum of
$\prod_i\eta_q(\mathfrak{a}_i(z_i+z_i^q)-a_i-b_i)$ over $z_i\in\FF_{q^2}^\times$
with $z_i^{q+1}=1/\mathfrak{a}_i$ and $\prod_i z_i=1$.

The alternating trace of Frobenius composed with $\iota^*$ on the product character is $D_q$.
Indeed, apply the fixed-point formula to the $q$-power map followed by $\iota$ and a sign change $\sigma$ on the smooth proper model.
The fixed points are simple since the differential of Frobenius is zero.
There are none on the boundary because a zero coordinate would have
to equal a pole. The base coordinates satisfy precisely the norm
conditions in $D_q$. If some $y_i=0$, the two choices of $\sigma_i$
cancel in the weighted count. Otherwise each lift prescribes the unique signs
\[
 \sigma_i=\gamma_i z_i y_i^{q-1},
 \qquad (\gamma_i z_i y_i^{q-1})^2
      =\mathfrak{a}_i z_i^2 f_i(z_i^q)/f_i(z_i)=1 .
\]
Their product equals $(\prod_i y_i)^{q-1}$. Since
$f_i(z_i)/z_i=\mathfrak{a}_i(z_i+z_i^q)-a_i-b_i$ lies in $\FF_q$ and
$\prod_i z_i=1$, this product is the summand in $D_q$.
Averaging over the sixteen lifts gives the asserted trace.
Concentration in degree three changes its sign in the ordinary trace,
so the plus projector has trace $u_r=-(\widetilde C_q+D_q)/2$.
For the elliptic description, pair the rows so the signs
$\eta_p(\mathfrak a_i)$ agree within each pair. Such a pairing exists
because their product is one. Put $h_i=a_i/\gamma_i$ and
$\tau(u)=u+u^{-1}$. For a pair $\{i,j\}$ set
$Q_{ij}(v)=(v-\tau(h_ih_j))(v-\tau(h_i/h_j))$.
The roots are rational over $\FF_p$ since $\gamma_i\gamma_j$ and
$\gamma_i/\gamma_j$ are fixed by Frobenius. The two roots differ by
$(h_i-h_i^{-1})(h_j-h_j^{-1})\ne0$. A root shared between pairs
would force a forbidden transversal product, by $\prod_i\gamma_i=1$.
For the smooth projective model $E$ of the quartic
$y^2=Q_{ij}(v)Q_{kl}(v)$, the character-sum evaluation
\cite[Theorem~5.1]{SL10} gives
\begin{equation}\label{eq:elliptictrace}
 u_r=q\,a_q(E),\qquad a_q(E)=q+1-\#E(\Fq).
\end{equation}
For the displayed numerical fibre $\lift$ one can take
$E\colon y^2=\tfrac{10}{7}x(x-1)(x-\tfrac{35}{3})$.
Here is a check of this particular twist for all good primes.
Pair $1$ with $j$ and let $k,l$ be the remaining indices.
Set $t=\gamma_1\gamma_j v$ and $Y=(\gamma_1\gamma_j)^2 y$.
The four roots in $t$ are
\[
 a_1a_j+b_1b_j,\quad a_1b_j+b_1a_j,\quad
 \mathfrak a_1\mathfrak a_j(a_ka_l+b_kb_l),\quad
 \mathfrak a_1\mathfrak a_j(a_kb_l+b_ka_l).
\]
Call them $A,B,C,D$ in this order, and put $K=(B-D)/(B-A)$.
Substitution gives the following rational table, with $R$ defined
by the identity below.
\[
\begin{array}{c|rrrr|rr}
j&A&B&C&D&K&R\\ \hline
2&-17&-7&31/7&7&-7/5&28/15\\
3&23/9&25/9&65/9&-25/9&25&600/7\\
4&-6/7&-3/14&6/7&74/63&-175/81&22400/729
\end{array}
\]
In each row $\lambda=K(C-A)/(C-D)=35/3$ and
\[
 (10/7)K(K-1)(K-\lambda)=\mathfrak a_1\mathfrak a_j R^2.
\]
Consequently $x=K(t-A)/(t-D)$ and
$y'=R\gamma_1\gamma_jY/(t-D)^2$ satisfy
$(y')^2=(10/7)x(x-1)(x-\lambda)$.
This is an invertible rational change over $\FF_p$ for the chosen
pairing. The primes $2,3,5,7$ are excluded by the good-prime
conditions, and the four roots are distinct. Conversely every prime $p\ge11$
is good for this fibre. Indeed all row entries and their differences
are units there, and the absolute reduced numerators of
$\prod_i s_i-1$ run through $\{2,3,5,6,7,8,16,25\}$ by the
sixteen substitutions. The change therefore
identifies the smooth projective models over $\FF_p$ and over
every extension. The proof of \cref{prop:inputs} itself does not
require this elliptic description.

\section{Finite precision beyond the first slope interval}\label{sec:digits}

We prove \cref{thm:digit}. The starting point is the coefficient and trace method of
Dwork, in the finite-matrix form exemplified by Harvey~\cite[Theorem~3.1]{digitHarvey}
and the polytope version in Kyng~\cite[\S2]{digitKyng}. We give the argument
because we need a multiplicative character, an interior trace and a drop in
the size of the matrix used to recover an exterior coefficient.

\subsection{A polynomial approximation on the torus}
Let $M$ be a lattice of rank $n$, let $f\in\Zp[M]$ have support in a full-dimensional
lattice polytope $\Delta$, and fix $1\le m\le p-1$. Write
$\theta=m/(p-1)$, $q=p^r$ and $\xi_q(y)=[y]^{(q-1)\theta}$, including zero.
This is a character with values in $\Zp$ on nonzero elements. For a nonempty
face $\tau$ of $\Delta$ define
\[
 E_r(\tau)=\frac{1}{(q-1)^n}
 \sum_{x\in\operatorname{Hom}(M,\FF_q^\times)}\xi_q(\bar f_\tau(x)),\qquad
 E_r=\sum_{\varnothing\ne\tau\le\Delta}(-1)^{n-\dim\tau}E_r(\tau).
\]
Compared with \cref{eq:kummer-count}, the normalising denominator is retained
to all precisions. For $0\le h<m$ put $f_p=f(x^p)$ and
\[
 \Psi_h=f^{m-h}\sum_{j=0}^h\binom{-\theta}{j}(f^p-f_p)^j f_p^{h-j}.
\]
Its support lies in $(p-1)(h+\theta)\Delta$. The binomial coefficients
are $p$-integral by polynomial continuity from nonnegative integers.
Let $V_h$ be the free $\Zp$-module of polynomials supported on the lattice
points in the interior of $(h+\theta)\Delta$. Put $g=\operatorname{rank} V_0$.
Define $A_h(v)=\mathcal C_p(\Psi_h v)$, where $\mathcal C_p$ keeps
the exponents in $pM$ and divides those exponents by $p$. The support bound
and convexity show $A_h(V_h)\subseteq V_h$.

\begin{lemma}[Interior trace]\label{lem:r4int}
For every $r\ge1$ one has
\[
 \operatorname{tr}(A_h^r)\equiv E_r\pmod{p^{h+1}} .
\]
\end{lemma}
\begin{proof}
First use all lattice points of $(h+\theta)\Delta$. The matrix entries
are $[x^{pu-v}]\Psi_h$. If the output $u$ is on a face, equality in
the exposing inequality forces the input to be on that face and the
coefficient to come from the same exposed part. Thus for every face
we can use its closed point set, replacing $f$ by $f_\tau$ in the formula.
Here and below a face means a face of the specified support polytope,
even if all its coefficients reduce to zero.

For a closed face the trace of the $r$-th power sums the coefficients at
exponents $(q-1)u$ of $\prod_{i=0}^{r-1}\Psi_{h,\tau}(x^{p^i})$.
Indeed the coefficient condition on the first exponent gives the required
divisibility by $p$ for the first transition. The remaining equations
follow by dividing by $p$ and repeating. Each intermediate point stays
on the scaled face by convexity, and the final point is $u$. Conversely
a closed path gives just this telescoping exponent. All exponents in
$(q-1)M$ in the product are included by the support bound. By character
orthogonality the sum is the average value over Teichm\"uller points.

Evaluate there and write $y_i=f_\tau(x^{p^i})$ with cyclic indices.
If the reduction vanishes, all $y_i$ vanish modulo $p$ and each summand
in a factor is divisible by $p^{(m-h)+j+h-j}=p^m$. Otherwise all are units.
As $y_i^p/y_{i+1}\in1+p\mathcal O$, the binomial expansion gives
\[
 \prod_i\Psi_{h,\tau}(x^{p^i})\equiv
 \prod_i y_i^{m-h} y_{i+1}^{h}
       (y_i^p/y_{i+1})^{-\theta}
 =Y^m(Y^{p-1})^{-\theta}\pmod{p^{h+1}},
 \quad Y=\prod_i y_i\in\Zp^\times.
\]
The powers on principal units are continuous binomial powers, so this
last expression is the $m$-th power of the Teichm\"uller part of $Y$.
The reduction of $Y$ is the norm of $\bar f_\tau(\bar x)$, giving precisely
$\xi_q(\bar f_\tau(\bar x))$. Finally a closed path meeting a proper face
stays in that face by the exposing inequality. Alternating over faces
keeps just the interior paths by the Euler relation for faces. This proves
the congruence.
\end{proof}

\subsection{Lowering the level for exterior coefficients}
Set $\mathcal E(T)=\exp(-\sum_{r\ge1}E_rT^r/r)$ and $g_j=\operatorname{rank}V_j$.
For $0\le s\le h<m$ and $k\ge0$ put
\[
 w_s(k)=\sum_{j=0}^{s-1}\max(0,k-g_j).
\]
This notation measures simultaneous restrictions on the possible image dimensions.

\begin{theorem}[Lowering the level]\label{thm:lower}
For $1\le k<p$ and $0\le s\le h<m$ one has
\[
 [T^k]\mathcal E(T)\equiv [T^k]\det(1-TA_s)
 \pmod {p^{\min(h+1,\,s+1+w_s(k-1))}} .
\]
Moreover $[T^k]\det(1-TA_h)$ has valuation at least $w_h(k)$.
\end{theorem}
\begin{proof}
Newton's recursion and \cref{lem:r4int} identify the left side with the
level-$h$ determinant coefficient modulo $p^{h+1}$, as $1,\ldots,k$ are units.
If $f=0$ both determinants are one, so suppose $f\ne0$. Write $A_h$ as
a sum of operators $D_j$ indexed by the terms of $\Psi_h$. Then
\[
 D_j(V_h)\subseteq p^j f^{h-j} V_j .
\]
Indeed pull $f_p^{h-j}$ out of the Cartier operator as $f^{h-j}$.
The remaining exponent bound before division by $p$ is
$m-h+pj+h+\theta=p(j+\theta)$ with interior input, and the difference
$f^p-f_p$ is divisible by $p$. The spaces $f^{h-j}V_j$ are nested by
convexity. In a nonzero term of a $k$-rowed minor expanded by columns,
at most $g_j$ columns can have indices at most $j$. Thus at least
$\max(0,k-g_j)$ indices exceed $j$. Summing gives the claimed valuation.

If a term uses an index above $s$, its corresponding column costs at least
$s+1$ and the other columns cost at least $w_s(k-1)$. We can drop all
such terms at the indicated precision. The remaining operator maps into
$f^{h-s}V_s$. On an element $f^{h-s}v$ its value is $f^{h-s}A_s(v)$
by cancellation of exponents in the defining sum. Multiplication by
$f^{h-s}$ is injective. Over the fraction field the induced map on the
quotient is zero, so the determinant of one minus the truncated operator
times $T$ equals $\det(1-TA_s)$, also over the integer ring.
\end{proof}
In particular when $g=1$, level one suffices for coefficient $k$ modulo
$p^k$ as soon as $2\le k\le m$. One can take $h=k-1$ in the proof.
The restriction on $k$ avoids division by a nonunit in Newton's recursion.

\subsection{Faces of the projected cube}
We now apply the result with $\Delta$ the image of $[0,2]^4$ in
$M_\RR=\RR^4/\RR(1,1,1,1)$, $\theta=1/2$ and $f$ as in
\cref{ss:digitstatement}. A lattice class lies in the interior of
$(h+1/2)\Delta$ exactly when its coordinate range is less than $2h+1$.
Indeed a diagonal translation must put all entries strictly between zero
and $2h+1$. The closed polytope is given by the corresponding weak
inequalities on pairwise differences. Thus $g_0=1$ and $g_1=3^4-2^4=65$.

Let $w_r$ be the trace on $W$, and use $e_j$ from \cref{eq:Cq}, depending
on $r$ and distinct from the column $e$. We claim
\begin{equation}\label{eq:interiorfour}
 E_r=\frac{w_r+u_r+q^3(e_1+e_3)+(q^2+q^3)e_2}{(1-q)^3}.
\end{equation}
The full face gives $T_q/(q-1)^3$. A nonzero exposing vector has sum zero.
Its positive set $I$ and negative set $J$ are both nonempty, and its zero
set $S$ labels the free rows. Every such ordered partition occurs once
as a face, of dimension $|S|$. Indeed the free coordinate directions
are independent in the quotient, and the normal cone is determined by
the strict signs on the remaining rows. The fixed upper endpoints contribute
$\prod_{i\in I}\varepsilon_i$ since the monomials are squares. Each free row
contributes $(-1-\varepsilon_i)/(q-1)$ by the quadratic character sum. Indeed completing the square reduces the full affine sum to $\varepsilon_i\sum_z\eta_q(z^2-\delta)$ for $\delta\ne0$. The conic $(z-y)(z+y)=\delta$ has $q-1$ points, so that sum equals $-\varepsilon_i$. Removing the value at zero subtracts one. The free variables can be chosen independently.

After the alternating sign, each proper face contributes
$-\prod_{i\in I}\varepsilon_i\prod_{i\in S}(1+\varepsilon_i)/(q-1)^{|S|}$.
For a given monomial on $j$ labels its coefficient is the negative of
\[
 \sum_{i=1}^j\sum_{l=1}^{4-j}\binom ji\binom{4-j}l(q-1)^{i+l-4}
 =\frac{(q^j-1)(q^{4-j}-1)}{(q-1)^4}.
\]
Insert $-T_q=w_r+u_r+e_1+(q+1)e_2+e_3$ from \cref{eq:traceW}.
After multiplication by $(1-q)^3$ the coefficients left on $e_1,e_3$
are $1-(1-q^3)=q^3$, and the one on $e_2$ is
$1+q-(1-q)(1+q)^2=q^2+q^3$. This proves \eqref{eq:interiorfour}.

\subsection{Removing the complementary plane and the torus factors}
Write $D(T)=\det(1-TA_1)$. The matrix of the term of index zero is $er$,
since $V_0$ consists of constants. The term of index one is
$-(H-er)/2=pB$, so $B$ is integral. By multilinearity, or the rank-one
determinant identity,
\[
 D(T)=\det(1-pTB)-T r\,\operatorname{adj}(1-pTB)e.
\]
The first summand has degree-$k$ coefficient in $p^k\Zp$. Therefore
$p^{1-k}[T^k]D(T)\equiv[Z^k]J(Z)\bmod p$ for $k\ge1$.
By \cref{thm:lower} with $h=4,s=1$, the same holds for $\mathcal E$
through degree five.

The trace identity \eqref{eq:interiorfour} translates into the convergent
formal product
\[
 \mathcal E(T)=P_p(T)\,U_p(T)\,P_p(pT)^3\,V(T),
 \qquad [T^i]V(T)\in p^{2i}\Zp\quad(i\ge1),\qquad V(0)=1.
\]
In fact expand $(1-q)^{-3}=\sum_{j\ge0}\binom{j+2}2 q^j$.
Each $q^jw_r$ contributes $P_p(p^jT)$ and each $q^ju_r$ contributes
$U_p(p^jT)$. The complementary plane has slopes at least one.
The remaining terms from the boundary have at least two powers of $q$,
and each product of the signs is the $r$-th power of a fixed sign.
All omitted factors thus have the stated divisibility. This argument
also proves coefficientwise convergence of the product.
The complementary plane has determinant $p^3$ by the perfect alternating
pairing and Frobenius multiplier.

By \cref{prop:inputs} and its proof the Hodge slopes of $W$
begin with $0,1,1,1,1$. At each Newton break, the sum of the
smallest slopes is the Newton number of the corresponding slope
subspace. Weak admissibility bounds this below by its Hodge number,
which is at least the sum of the same number of smallest ambient
Hodge slopes by the induced filtration. Convexity of the Hodge
polygon gives the comparison also between breaks. Thus
$v_p(c_i)\ge i-1$ for $1\le i\le5$. Substitute
$T=Z/p$ and multiply the product by $p$ before reducing modulo $p$,
working through degree five. The first factor becomes
$p+\sum_{i=1}^5p^{1-i}c_i Z^i$, the second reduces to $1-aZ$,
the third to $(1+c_1Z)^3$ and the last to one. This proves the formula
of \cref{thm:digit}, including the assertion about $c_1$.

\subsection{A certificate at the prime of height two}
Here are details permitting verification with integer arithmetic. For any
nonnegative exponent $d$ put $b_{i,j}=[z^j]f_i(z)^d$, understood as zero
outside $0\le j\le2d$. For a representative $w\in\ZZ^4$,
\[
 [z^w] f^d=\sum_{k=-\min w_i}^{2d-\max w_i}\prod_{i=1}^4 b_{i,k+w_i}.
\]
This just sums the coefficients on the diagonal coset. Use $d=1,m-1,m-1+p$
modulo $p^2$. With the rational parameters reduced modulo $p^2$ and
$p=2693$, the two sets of residues determining the adjugate are
\[
 \begin{array}{c|rrrrr}
 i&1&2&3&4&5\\ \hline
 \operatorname{tr}(B^i)&1672&1408&192&2175&443\\
 rB^{i-1}e&0&2521&36&2692&341
 \end{array}
\]
Newton recursion gives the first five coefficients after the constant in
$\det(1-ZB)$ as $1021,2114,1432,2045,68$. Multiply this series by
$-\sum_{i=1}^5 rB^{i-1}e\,Z^i$ modulo $Z^6$ to obtain
$0,172,531,1000,1221$ for $J$. Counting on the elliptic curve of
\cref{eq:elliptictrace} gives $a=-54$. Division by $1+54Z$ now gives
the five residues displayed in \cref{thm:digit}. In particular $v_p(c_2)=1$
and $v_p(c_5)=4$. The lower polygon from degree zero to five has vertices
$(0,0),(2,1),(5,4)$, since $v_p(c_1)\ge1$ and $v_p(c_i)\ge i-1$ at
$i=3,4$. The remaining half follows from $c_{5+j}=p^{3j}c_{5-j}$.
The reflected slopes are at least two, so the two halves do form the
lower polygon. This finishes the proof of \cref{thm:digit}.

In particular the original height computation detected only the first
segment. The coefficient of degree five gives the second vertex needed
for the complete answer. At all $779$ primes $11\le p\le6000$ the last
digit is nonzero. Except at $2693$, the first digit is nonzero too.
Thus in this interval all the other polygons have slopes
$0,1,1,1,1,2,2,2,2,3$. This finite observation gives no assertion about
the frequency of such polygons beyond the tested range.

\section{A finite determinant at arbitrary precision}\label{sec:higher}

We prove \cref{thm:highmain}. The point-counting interpretation of the
Cartier operator and its expansion by pole order have a direct precedent
in Beukers and Vlasenko~\cite[\S2 and Appendix, Theorem~A.1]{BV1}.
Here the indices of the monomials move with the Kummer characters.
We work with finite polynomial spaces. Two issues are the precision of an
exterior coefficient of degree divisible by $p$ and the size of the spaces
needed to compute it. We treat the former by closed points, the latter
by keeping track of both ends of each matrix entry around the cycle.

\subsection{The polynomial spaces}
Use the notation of \cref{ss:alllevels}, with $c$ modulo $a$ and factor index $i$.
If some $\bar f_i$ is identically zero then all $C_r$ vanish and
$\mathcal E_Q=1$. In this case use zero transition matrices throughout.
The dimensions are still nondecreasing by translating the indices by a
lattice point of $\sum_i\Delta_i$.
Otherwise write
\[
 f_{i,c}=\sigma^c f_i,\quad F_c=\prod_i f_{i,c},\quad
 h_{i,c}=f_{i,c+1}(x^p),\quad L_{i,c}=f_{i,c}^p-h_{i,c}\in p\mathcal O[x^{\pm1}].
\]
Put $d_{i,c}=p\theta_{i,c+1}-\theta_{i,c}$ and $d_c=\min_i d_{i,c}$.
Let $V_{c,l}$ be the free module over $\mathcal O$ on the $g_{c,l}$ formal
monomials in \cref{ss:alllevels}, with exponents in $\beta_c+\ZZ^n$.
Use the operator $\mathcal C_c$ keeping the exponents in
$p(\beta_{c+1}+\ZZ^n)$ and dividing them by $p$. It satisfies
$\mathcal C_c(A(x^p)v)=A(x)\mathcal C_c(v)$ for integral exponents of $A$.

Multiplication by $F_c$ maps $V_{c,l-1}$ into $V_{c,l}$, by adding the
support polytopes. Modulo $p$ it is injective, since a common monomial shift
reduces the assertion to the integral domain of Laurent polynomials.
Thus we can choose lists $\mathcal B_{c,l}\subset V_{c,l}$, of sizes
$g_{c,l}-g_{c,l-1}$ with $g_{c,-1}=0$, giving a basis at every cutoff $s$,
\begin{equation}\label{eq:r5adapt}
       \{F_c^{s-l}v:\ 0\le l\le s,\ v\in\mathcal B_{c,l}\}
                      \quad\text{for }V_{c,s}.
\end{equation}
Indeed extend the preceding list modulo $p$ and lift the extra vectors.
A square matrix invertible modulo $p$ over $\mathcal O$ is invertible over
$\mathcal O$. We call $l$ the level of such a vector. The dimensions tend
to infinity since the total polytope has full positive dimension.

\subsection{Finite matrices and the precision rule}
For a level $l$ define two nonnegative integers
\[
 t_c(l)=\left\lceil\frac{l-d_c}{p}\right\rceil,\qquad
 w_c(l)=l-t_c(l).
\]
Both are nondecreasing and increase by at most one at a step. In
particular $w_c(l)\to\infty$. Choose any cutoffs $s_c\ge0$. The formula
below on the basis \eqref{eq:r5adapt} defines
$M_c:V_{c,s_c}\to V_{c+1,s_{c+1}}$. Set $t=t_c(l)$, $S=s_{c+1}$. For
$t>S$ the image is zero. Otherwise put
\begin{equation}\label{eq:r5operator}
\begin{aligned}
 M_c(F_c^{s_c-l}v)
    &=\mathcal C_c\left(v\prod_i f_{i,c}^{d_{i,c}-l+pt}
                           \,U_{i,c}(t,S)\right),\\
 U_{i,c}(t,S)
    &=\sum_{r=0}^{S-t}
        \binom{-\theta_{i,c+1}-t}{r}L_{i,c}^{r}h_{i,c}^{S-t-r}.
\end{aligned}
\end{equation}
All powers are nonnegative. The binomial coefficients are $p$-integral.
For the support calculation on the $i$th polytope use
\[
 (\theta_{i,c}+l)+(d_{i,c}-l+pt)+p(S-t)
                   =p(\theta_{i,c+1}+S).
\]
The input is interior, so the output is interior as well.

Write $D_{\mathbf s}(T)=\det(1-T M_{a-1}\cdots M_0)$.
Let $\rho_c(k)$ be the sum of the first $k$ terms of the increasing
list of $w_c(l)$ with multiplicities $g_{c,l}-g_{c,l-1}$, starting with
$l=0$. Set $\rho_c(0)=0$.

\begin{theorem}[Precision of every exterior coefficient]\label{thm:allorders}
For $k\ge1$ one has
\begin{align}
 \vp([T^k]\mathcal E_Q)&\ge\sum_c\rho_c(k),\label{eq:r5val}\\
 \vp([T^k](\mathcal E_Q-D_{\mathbf s}))
 &\ge\min_c\left(w_c(s_c+1)+\rho_c(k-1)
                       +\sum_{u\ne c}\rho_u(k)\right).\label{eq:r5err}
\end{align}
Both inequalities hold also with $w_c(l)$ replaced throughout by
$\min(l,p-1)$ when there is one factor, using the list for that weight.
In the latter assertion the matrices still use the original $t_c(l)$.
\end{theorem}

\subsection{Closed points and an auxiliary determinant}
We first identify the limit without dividing any trace modulo $p$.
Fix a common large level $H$, and set $t=t_c(H)$ separately at each
transition. Define
\[
 \Phi_{c,H}=\prod_i
       \left(f_{i,c}^{d_{i,c}-H+pt} U_{i,c}(t,H)\right),
 \qquad A_{c,H}(v)=\mathcal C_c(v\Phi_{c,H}) .
\]
These are maps from $V_{c,H}$ to $V_{c+1,H}$ using the same multiplier
on all input vectors. Put
\[
 N_H=\min_{c,i}\{H-t_c(H)+1,\ d_{i,c}+(p-1)t_c(H)\}.
\]
This tends to infinity. We claim the coefficientwise congruence
\begin{equation}\label{eq:r5first}
 \det(1-TA_{a-1,H}\cdots A_{0,H})
                       \equiv\mathcal E_Q(T)\pmod{p^{N_H}}.
\end{equation}

\emph{Step 1. Trace on a face.}
First permit all points of the closed weighted polytope in each copy.
Polytopes at the different positions have the same normal fan since
each coefficient of each $\Delta_i$ is positive. A common exposing
form describes corresponding faces. A path reaching an exposed face
must have begun that step in the corresponding face by equality in
the support bound. The required part of $\Phi_{c,H}$ is obtained by
using only the matching face of each $f_i$, including in $L_{i,c}$.

For $q=Q^r$, the trace of $r$ turns on a closed face sums the
coefficients of
$\prod_{\nu=0}^{ar-1}\Phi_{\nu,H,\tau}(x^{p^\nu})$
at exponents $(q-1)u$ with $u\in\beta+\ZZ^n$. Indeed the total
support lies in $(q-1)$ times the initial weighted face, by telescoping.
If $e_\nu$ is the exponent chosen in the $\nu$th factor before
substitution, the intermediate index at step $j$ is
\[
 (u+\sum_{\nu<j}p^\nu e_\nu)/p^j
    \in p^{ar-j}u+\ZZ^n=\beta_j+\ZZ^n .
\]
The support bound places this index on the required face. Conversely the
transition equations telescope and give the stated coefficient.
By orthogonality the sum is the average on Teichm\"uller points of the
torus, with extra factor $[x]^{-(q-1)\beta}$. Alternation with signs
$(-1)^{n-\dim\tau}$ keeps exactly the interior paths, by the face Euler
relation. This argument takes place in characteristic zero.

\emph{Step 2. Weight at one closed point.}
Let $x$ have degree $e$ over $\FF_Q$. Group the $ae$ evaluations on
its orbit, including the coordinate character, into a weight $W_{x,H,\tau}$.
At degree $r=eu$ the weight is its $u$th power. For the coordinate character
this follows by adding the exponents $Q^{ej}(Q^e-1)\beta$ for $0\le j<u$.
For one factor let $y_\nu=(\sigma^\nu f_{i,\tau_i})([x]^{p^\nu})$,
with the notation $f_{i,\tau_i}=(f_i)_{\tau_i}$. These values are
Witt conjugates with cyclic indices. If their residues vanish, the
$\nu$th factor has valuation at least
$d_{i,\nu}-H+pt+H-t=d_{i,\nu}+(p-1)t$, since both $L$ and $h$
vanish modulo $p$ there. Otherwise write $y_\nu=[\bar y_\nu]z_\nu$
with $z_\nu\in1+p\mathcal O'$ in the unramified extension at $x$.
The binomial expansion gives, modulo $p^{N_H}$,
\[
 y_\nu^{d_{i,\nu}-H+pt}y_{\nu+1}^{H-t}
       (y_\nu^p/y_{\nu+1})^{-\theta_{i,\nu+1}-t}.
\]
The principal-unit part is
$z_\nu^{-\theta_{i,\nu}-H}z_{\nu+1}^{\theta_{i,\nu+1}+H}$.
This telescopes. The Teichm\"uller part equals
$[\bar y_\nu]^{d_{i,\nu}+(p-1)H}$. In the orbit product the extra
exponent $H(Q^e-1)$ vanishes on the units, and the remaining exponent
is $(Q^e-1)\theta_i$. The binomial laws on $1+p\mathcal O'$ follow
by continuity in $\ZZ_p$, valid also at two. Thus the computed closed
point weight is congruent to the exact one in \eqref{eq:kummer-count}
at degree $e$, denoted by $W_{x,\tau}$.

\emph{Step 3. Passage to coefficients.}
For $n\ge1$ write $b_m=\binom{n+m-1}{m}$. The characteristic-zero
trace identity of Step 1 gives the determinant on the left of
\eqref{eq:r5first} as
\[
 \prod_{\tau}\prod_{x}\prod_{m\ge0}
 \left(1-Q^{me} W_{x,H,\tau}T^e\right)^{(-1)^{\dim\tau}b_m}.
\]
Here $x$ runs over closed points of the full torus, with $e=\deg x$.
Indeed the sign of the averaging denominator changes the face sign
to $(-1)^{\dim\tau}$, and
$(1-Q^r)^{-n}=\sum_m b_m Q^{mr}$. The $e$ conjugates of $x$ cancel
the factor $e$ from the logarithm in degree $eu$. The same formula with
$W_{x,\tau}$ gives $\mathcal E_Q$. All factors and inverses are integral
and the products converge coefficientwise. Step 2 therefore gives
\eqref{eq:r5first} at every degree with its full precision.

\subsection{Adapted columns and the cost of discarding a level}
We now prove the precision rule. The use of compatible bases will
permit truncation at different levels in different copies.

\begin{proof}[Proof of \cref{thm:allorders}]
\emph{Step 1. Replace each column separately.}
Take $s_c=H$ at every position. On a vector $F_c^{H-l}v$, the operator
$A_{c,H}$ has the formula \eqref{eq:r5operator} with $t_c(H)$ in
place of $t_c(l)$. The two formulas are congruent modulo $p^{N_H}$.
To see this, work temporarily in the $p$-adic completion of the
Laurent ring localised at the $f_{i,c}$ and $h_{i,c}$. These polynomials
are nonzero modulo $p$, so divisibility of an original polynomial by
$p^m$ in this completion implies divisibility coefficientwise. Indeed
modulo $p^m$ a product of the denominators cannot kill a nonzero
polynomial, as seen after extracting its common power of $p$.
For either value of $t$, the $i$th multiplier is congruent to
\[
 f_{i,c}^{d_{i,c}-l+pt}h_{i,c}^{H-t}
       (1+L_{i,c}/h_{i,c})^{-\theta_{i,c+1}-t}
                    \pmod {p^{N_H}}.
\]
This expression is independent of $t$ since $1+L_{i,c}/h_{i,c}=f_{i,c}^p/h_{i,c}$.
Extracting coefficients and changing integral bases preserve the
congruence. Consequently $D_{(H,\ldots,H)}$ tends to $\mathcal E_Q$,
by \eqref{eq:r5first}.

\emph{Step 2. Expand a transition.}
Choose one index $r_i$ from each $U_{i,c}$. Put $b=t_c(l)+\max_i r_i$.
The output vector at level $H$ lies in
\[
              p^{\sum_i r_i} F_{c+1}^{H-b} V_{c+1,b}.
\]
In fact $h_{i,c}^{H-b}$ pulls through $\mathcal C_c$ for each $i$,
and the residual support bound is the one for cutoff $b$. Thus the
contribution to an adapted coordinate of level $u$ is zero unless
$u\le b$. Its value in that coordinate is independent of $H$ for
$H\ge b$, by \eqref{eq:r5adapt}. Its valuation is at least $b-t_c(l)$.

\emph{Step 3. Follow a determinant term.}
The degree-$k$ coefficient up to sign is the trace of the $k$th
exterior power of the cyclic product. Expand by Cauchy--Binet, choosing
$k$ distinct indices at each copy, then expand the minors and the terms
of Step 2. Each selected index occurs once as an input and once as an
output. The valuation is bounded below by
\[
       \sum_{\text{indices at }c,\ \text{all }c}w_c(l)
                      +\sum_{\text{transitions}}(b-u)
\]
because the sum of the input levels equals that of the output levels.
This gives \eqref{eq:r5val}. For $H\ge\max s_c$, the terms retained
in $D_{\mathbf s}$ are exactly those with $b\le s_{c+1}$ at every
transition out of $c$. This condition also ensures that all chosen
indices are retained. For a discarded transition ending at copy $c$,
the output of level $u$ and its surplus together cost at least
$w_c(u)+b-u\ge w_c(s_c+1)$ since $u\le b$ and $w_c$ is nondecreasing
with steps at most one. The other $k-1$ indices there cost at least
$\rho_c(k-1)$. This proves \eqref{eq:r5err} by taking the limit.
The growth of $w_c$ implies $\rho_c(k)/k\to\infty$, proving entireness.

\emph{Step 4. A sharper weight for one factor.}
Suppress $i$ and put $A_c(l)=\vp(\prod_{h=0}^{l-1}(\theta_c+h))$.
The factors divisible by $p$ are precisely those with
$h=d_c\bmod p$. There are $t=t_c(l)$ of them, hence
$A_c(l)=t+A_{c+1}(t)$. In Step 2 the chosen binomial coefficient has
valuation $A_{c+1}(b)-A_{c+1}(t)-\vp((b-t)!)$. Including $L_{c}^{b-t}$
gives the lower bound
\[
 b-\vp(b!)+A_{c+1}(b)-A_c(l)
   \ \ge\ \min(b,p-1)+A_{c+1}(u)-A_c(l).
\]
For $b<p$ the factorial is a unit. For $p=2$ and $b\ge1$ use
$\vp(b!)\le b-1$. For $p\ge3$ and $b\ge p$ use
$\vp(b!)\le(b-1)/(p-1)$. The $A$ terms telescope in each determinant
term. Every output contributes at least $\min(u,p-1)$ and a discarded
transition into copy $c$ contributes at least $\min(s_c+1,p-1)$
in its place. This proves both bounds for the second weight.
\end{proof}

\subsection{Integral slopes and all-degree precision}
Write $w_c$ for either admissible choice of weight. Fix an integer $j\ge0$
for which there are cutoffs satisfying $w_c(s_c+1)>j$ at every copy.
Such cutoffs always exist for the first weight. Put
\[
 B_j(w)=\sum_c\sum_{l\ge0}\max(0,j-w_c(l))(g_{c,l}-g_{c,l-1}).
\]
It is finite under the stated strict inequality.

\begin{corollary}\label{cor:r5all}
One has the coefficientwise congruence of integral series
\[
 p^{B_j(w)}\mathcal E_Q(Z/Q^j)
        \equiv p^{B_j(w)}D_{\mathbf s}(Z/Q^j)\pmod p .
\]
The common reduction has degree at most $\min_c g_{c,s_c}$ if nonzero.
For a single weight on the factors and $j\le p-2$ one may take
$s_c=j$ and $B_j(w)=B_j$ as in \cref{thm:highmain}.
In particular for the data of \cref{lem:r4int} with $p$ odd, writing
$g=g_0$ for the initial dimension, one has
\[
  [T^k]\mathcal E(T)\equiv[T^k]\det(1-TA_1)
                       \pmod {p^{k-g+1}}\qquad (k\ge g).
\]
Here $A_1$ is defined by the same polynomial formula even if $m=1$.
\end{corollary}
\begin{proof}
In any copy $\rho_c(k)\ge jk-\sum_l (j-w_c(l))_+(g_{c,l}-g_{c,l-1})$,
where $x_+=\max(x,0)$. In \eqref{eq:r5err} use this inequality with
$k-1$ at the distinguished copy and note that $w_c(s_c+1)\ge j+1$.
After rescaling, \eqref{eq:r5val} gives integrality and \eqref{eq:r5err}
gives the congruence. Every minor product vanishes above the smallest
dimension. In the common-weight case combine the factors first, then use
$w_c(l)=\min(l,p-1)$ and telescope the sum defining $B_j(w)$.
For the last assertion $d_0=m\ge1$, so $t_0(0)=t_0(1)=0$ and
\eqref{eq:r5operator} on $V_{0,1}$ is precisely the displayed operator
of \cref{lem:r4int}. If $\bar f=0$ the general zero-matrix convention
needs a check here. Each entry of $A_1$ then lies in $p^m\Zp$ because
both terms of its defining multiplier are divisible by $p^m$. For $g>0$
this suffices. If $g=0$ both occurrences of
$f^{m-1}f_p$ give image in $fV_{0,0}=0$, so only $f^{m-1+p}$ remains,
divisible by $p^{m-1+p}$. Thus for $k\ge1$ the valuation is at least
$2k\ge k+1$. The constant terms agree.
\end{proof}

\begin{corollary}[The width of the slope-one segment]\label{cor:r5slope}
In the common-weight case at odd $p$, put
$\mathcal H(Z)=p^{B_1}\mathcal E_Q(Z/Q)\bmod p$.
Let $P$ be the slope-$<1$ part of $R$ after cancellation,
$d=\deg P$, and let $m_0$ be its unit-root multiplicity. Write $m_1$
for the number of reciprocal roots of $R$ of slope one minus the number
of its reciprocal poles of that slope, counting multiplicity.
Then $\mathcal H\ne0$ precisely if
$\sum_{\lambda<1}m_\lambda(1-\lambda)=D/b$. In this case
\[
 \operatorname{ord}_{Z=0}\mathcal H=d,\qquad
 \deg\mathcal H=d+m_1+n m_0 .
\]
\end{corollary}
\begin{proof}
By the closed point product,
$\mathcal E_Q(T)=\prod_{m\ge0}R(Q^mT)^{b_m}$.
After cancellation $R$ has only integral reciprocal roots and poles
by \cref{sec:kummer}. For $m>0$, the functions $R(Q^mT)$ and their inverses are analytic units on $|T|_p<Q$. Since $\mathcal E_Q$ is entire by \cref{thm:allorders}, the part of $R$ below one is a polynomial. Write $m_\lambda$ for its multiplicities. At slope one the deficit bound $\sum_{\lambda<1}m_\lambda(1-\lambda)\le D/b$ follows from integrality in \cref{cor:r5all}: the least valuation of the coefficients of $\mathcal E_Q(Z/Q)$ is $-a\sum_{\lambda<1}m_\lambda(1-\lambda)$ by the Newton polygon theorem, since its zeros strictly inside that disc are precisely the ones just described. Work over the valuation ring of a finite splitting field.
For a reciprocal root $\alpha$ below one factor out
$-\alpha/Q$ from $1-\alpha Z/Q$. The remaining polynomial reduces to
$Z$. The total valuation of the extracted scalars including $p^{B_1}$ is
\[
 B_1-a\sum_{\lambda<1}m_\lambda(1-\lambda)\ge0,\qquad B_1=aD/b .
\]
All other factors in the product after rescaling are integral units
as formal series. Those of strictly positive shifted slope reduce to
one. If the displayed valuation is positive the reduction is zero.
Otherwise it is a nonzero scalar times $Z^d$ times the reductions of
the slope-one part of $R(Z/Q)$ and the unit part of $R(Z)^n$.
The latter two rational functions have constant term one, with
degree differences $m_1$ and $nm_0$ preserved under reduction because
every linear factor has unit leading coefficient. Cancellation preserves
these differences. Their product times $Z^d$ is a polynomial by
\cref{cor:r5all}. This proves both assertions and completes the proof
of \cref{thm:highmain}.
\end{proof}

\subsection{An identity in the four-row family}
The change from finite precision in the first five coefficients to all
degrees imposes additional identities on the $65$ by $65$ matrix.

\begin{corollary}[Degree collapse in the four-row family]\label{cor:r5collapse}
In the notation and good-prime range of \cref{thm:digit}, the reduction of
$J$ satisfies the polynomial identity
\[
 J(Z)=(1-aZ)(1+c_1 Z)^3
                   \sum_{i=1}^5 (c_i/p^{i-1}) Z^i .
\]
In particular every coefficient in degrees $10$ through $65$ vanishes
modulo $p$. At $2693$ the polynomial has order two and degree six.
\end{corollary}
\begin{proof}
Apply \cref{cor:r5all} with $g=1$ and the rank-one determinant formula
in \cref{sec:digits}. These give $p\mathcal E(Z/p)\bmod p=J(Z)$ at
every degree. In the geometric factorisation of $\mathcal E$ the
terms in $P_p$ of index $5+j$ with $1\le j\le4$ contribute valuation
at least $1-(5+j)+3j+4-j=j$ after rescaling and multiplying by $p$,
using $c_{5+j}=p^{3j}c_{5-j}$ and the Hodge bound. At $j=5$ the
valuation is six. The other factors reduce exactly as in \cref{sec:digits}.
At $2693$ one has $a=-54$, $c_1=0\bmod p$ and the second and fifth
normalised digits are units, giving the assertion.
\end{proof}

\subsection{All slopes and reconstruction over a cyclotomic field}
\label{ss:recovery}
The finite counts defining $M$ do not require a degree bound for $R$.
Indeed $\rho_c(k)/k$ is nondecreasing and tends to infinity.
One can stop at the first strict failure of the inequality defining
$M$. We give the precision for a direct recovery of $R$ as well
as the smaller precision that suffices for signed multiplicities.

\begin{proof}[Proof of \cref{thm:recovery}]
\emph{Step 1. The interval of possible slopes.}
The rationality argument in \cref{sec:kummer} expresses every
reciprocal zero or pole $\alpha$ of $R$ as an eigenvalue on compactly
supported cohomology of one of the smooth Kummer covers of open
subsets of the torus. Empty opens are omitted. All these covers have
dimension $n$. The character summands are direct summands over the
auxiliary coefficient field. We already know $\vp(\alpha)\ge0$.
By Poincar\'e duality $Q^n/\alpha$ occurs on ordinary cohomology
of the same cover. It is an algebraic integer. For the precise
integrality input, apply \cite[Appendix, Corollary~0.3]{R5DE}
to the constant family over the local field $\FF_Q((z))$. Invariance
of geometric \'etale cohomology under extension of algebraically
closed fields identifies the action of a geometric Frobenius lift
on this constant variety with geometric Frobenius over $\FF_Q$.
Hence $0\le\vp(\alpha)/a\le n$.

\emph{Step 2. A bound for both degrees.}
Write $E=\mathcal E_Q$. The formal identity
\begin{equation}\label{eq:rinvert}
 R(T)=\prod_{i=0}^n E(Q^iT)^{(-1)^i\binom ni}
\end{equation}
follows by logarithms and the binomial theorem. Since $E$ is entire
this is also a meromorphic identity, as is seen by clearing the
denominators and comparing entire series. For $k>M$,
\[
          \vp([T^k]E)\ \ge\ \sum_c\rho_c(k)>an k.
\]
Thus the last index attaining the minimum of
$\vp([T^k]E)-an k$ is at most $M$, since the constant term is one.
By the Newton polygon theorem, $E$ has at most $M$ zeros in the
closed disc $|T|_p\le p^{an}$ counted with multiplicity. Equivalently,
apply Weierstrass preparation to $E(Z/Q^n)$ after normalising its
Gauss norm. Each $E(Q^iT)$ has at most that many zeros there.
All zeros and poles of $R$ are in this disc by Step~1. The sums of
the even and odd binomial coefficients both equal $2^{n-1}$.
Cancellation can only decrease each total. This proves both bounds.

\emph{Step 3. Signed multiplicities without a saturation assumption.}
For any $0\le\lambda\le n$, every index minimising
$\vp([T^k]E)-a\lambda k$ lies in $[0,M]$ and its coefficient has
valuation at most $anM$. Thus precision $anM+1$ detects every face
of slope at most $n$, including its endpoints. If $e(\lambda)$ is the
horizontal length at normalised slope $\lambda$, taken as zero
when absent or negative in argument, the signed multiplicity for $R$
is exactly
\[
            \sum_{i=0}^n(-1)^i\binom ni e(\lambda-i).
\]
This is the divisor identity of \eqref{eq:rinvert}. Equal numbers
of distinct roots and poles at the same slope can disappear in this sum.

\emph{Step 4. Exact coefficients.}
If $H=0$ we have $R=1$. Otherwise choose any common denominator
$d\mid Q-1$ as in the Kummer construction, fix the corresponding
embedding of $L=\QQ(\mu_d)$ into the unramified coefficient field,
and let $f$ be the residue degree of this place of $L$ above $p$.
Set
\begin{equation}\label{eq:liftbound}
 A=\binom{4H-1}{2H}Q^{2nH},\qquad
                    p^{fN}>(2A)^{[L:\QQ]} .
\end{equation}
We claim that precision $p^N$ suffices. The coefficients of $R$
are algebraic integers of $L$ by its closed point products, with
integer exponents and roots of unity as local weights.
Under every complex embedding the absolute values of all reciprocal
zeros and poles are at most $Q^n$. Indeed the absolute value of
each conjugate of $C_r$ is at most the number of faces times
$(Q^r-1)^n$, by the character sum. Hence the defining exponential
and its inverse are holomorphic on $|T|<Q^{-n}$.
By the degree bounds, the absolute coefficients under each embedding
are majorised coefficientwise by $(1-Q^n T)^{-2H}$, using a geometric
series even for each numerator factor. Thus every coefficient through
degree $2H$ is bounded by $A$ in every embedding.

Two candidates for one such coefficient agreeing modulo $p^N$
at the chosen place have difference of absolute norm at most
$(2A)^{[L:\QQ]}$. If nonzero, its norm is divisible by $p^{fN}$,
since $p\nmid d$. This contradicts \eqref{eq:liftbound}. Existence
is supplied by $R$ itself. This procedure is finite because the ring of
integers in its Minkowski embedding is a lattice, and the bounded
box can be enumerated using any integral basis and outward bounds.
The residues are obtained by \eqref{eq:rinvert}, using the determinant
of \cref{thm:allorders} modulo $p^N$. Indeed for either precision
requested in the theorem it suffices to take, with $N$ that precision
exponent,
\[
 s_c=\left\lceil\frac{pN-d_c}{p-1}\right\rceil-1,
 \qquad
 w_c(s_c+1)=\left\lfloor
          \frac{(p-1)(s_c+1)+d_c}{p}\right\rfloor\ge N.
\]
Then \eqref{eq:r5err} holds to at least this precision in all degrees,
and every denominator series in \eqref{eq:rinvert} starts with one.

\emph{Step 5. Rational recovery.}
Solve the linear equations $B(T)R(T)=A_0(T)\bmod T^{2H+1}$
with $\deg A_0,\deg B\le H$ and $B(0)=1$ over $L$, using the
lifted coefficients. A solution exists. Cross multiplication of
two solutions gives a polynomial of degree at most $2H$ vanishing
through degree $2H$, hence zero. Reduce by the common divisor and
normalise. This recovers the two polynomials separately, and their
individual Newton polygons give all multiplicities without signs.
\end{proof}

\begin{corollary}[Separate bounds]\label{cor:r5separate}
Put $M_j=\max\{k:\sum_c\rho_c(k)\le ajk\}$ for $0\le j\le n$.
The degree bounds for the numerator and denominator can be replaced,
respectively, by
\[
 H_+=\sum_{i\ {\rm even}}\binom ni M_{n-i},\qquad
 H_-=\sum_{i\ {\rm odd}}\binom ni M_{n-i},
 \qquad 0\le i\le n.
\]
If $B=H_++H_->0$ the precision in \eqref{eq:liftbound} suffices with
$A=\binom{2B-1}{B}Q^{nB}$ in place of the earlier bound.
\end{corollary}
\begin{proof}
The zeros of $E(Q^iT)$ in the disc of Step~2 come from zeros
of $E$ of normalised slope at most $n-i$. Therefore there are
at most $M_{n-i}$ of them, counted with multiplicity. Sum separately
over the two parities. In Step~4 use $(1-Q^n T)^{-B}$ through degree
$B$, and in Step~5 use the degree bounds $(H_+,H_-)$. The cross
products have degree at most $B$.
\end{proof}

\begin{example}[A zero and a pole invisible in the signed count]\label{ex:r5opposite}
Let $Q=p\equiv3\bmod4$ and take the single untwisted factor
\[
                    (p+x+px^2)(1+y^2).
\]
Use the full square as Newton polytope. The two endpoint coefficients
of the first interval vanish on reduction. Its alternating count is
$1-p^r$. For the other interval both endpoints contribute $p^r-1$,
while the full interval contributes with a minus sign and omits
$1+(-1)^r$ roots. Its alternating count is $p^r+(-1)^r$.
Faces and signs multiply on the square. Hence
\[
 C_r=(1-p^r)(p^r+(-1)^r),\qquad
 R(T)=\frac{(1-pT)(1+T)}{(1-p^2T)(1+pT)} .
\]
The signed multiplicity at slope one is zero. Yet the numerator
and denominator have distinct reciprocal factors of that slope.
This explains the need for the final reconstruction in
\cref{thm:recovery} when the two lists are requested separately.
\end{example}

For small checks, the script \file{recovery.py} uses the determinant
in the adapted bases, integer characteristic polynomials and rational
interpolation. For the interval $[0,2]$ at $p=2$ with $\theta=1$
and $\beta=0$ one has $M=6$, $N=34$ in \eqref{eq:liftbound} with
$d=1$, and $s_0=66$. The matrix size is $133$. At $p=3$ the
corresponding values are $4,17,24,49$. The tests include the two
univariate factors in the example at $3$ and $7$.

\subsection{Trace lifting with variable precision and conjugate characters}
\label{ss:adaptive}
The coefficient bound in \cref{eq:liftbound} is sufficient even when
all coefficients are lifted in parallel. A successive lift can use much
smaller matrices. The extra factor $k$ comes from the Newton identities,
as in Kedlaya's precision estimate for curves
\cite[slide~11]{R5bKed}. Here we keep the error of each exterior
coefficient, allow poles, and distribute the precision over the places
above $p$.

Retain $L=\QQ(\mu_d)$ and $f$ from \cref{thm:recovery}. Write
$D=[L:\QQ]$, and $F$ for the number of nonempty faces including the
full polytope. Let $B$ be the sum of two specified upper bounds for the
reduced numerator and denominator degrees of $R$, for instance those in
\cref{cor:r5separate}. Assume $B>0$. For $1\le k\le B$ put
\[
                A_k=\min\{F(Q^k-1)^n,\ BQ^{nk}\}.
\]
Let $\Sigma$ be a nonempty set of places of $L$ above $p$.
To compute at a place $\mathfrak p$ in a fixed unramified field,
precompose the fixed embedding with a suitable cyclotomic automorphism
$\zeta_d\mapsto\zeta_d^v$. Multiply $\theta_i,\beta$ by $v$ and take
representatives as in \cref{ss:kummersetup}. This gives the conjugate
character sum because it raises each nonzero root of unity to the
$v$-th power and fixes zero. The faces correspond under their common
normal fan. The factors with exponent one still have exponent one.

\begin{theorem}[Successive lifting]\label{thm:r5btrace}
At each $\mathfrak p\in\Sigma$ suppose that $[T^k]\mathcal E_Q$
is known modulo $p^{N_{k,\mathfrak p}}$, where the series is formed
with the corresponding characters. Nonnegative integer precisions
suffice to recover $R$ exactly provided that for all $1\le k\le B$
\begin{equation}\label{eq:r5btrace}
           k^D p^{f\sum_{\mathfrak p\in\Sigma} N_{k,\mathfrak p}}
                      >(2A_k)^D.
\end{equation}
One finite determinant per selected place suffices. In particular use
the unbounded weights at that place and take $s_c\ge0$ with
\begin{equation}\label{eq:r5bcut}
 w_c(s_c+1)\ge
 \max_{1\le k\le B}
 \left\{ N_{k,\mathfrak p}-\rho_c(k-1)-\sum_{u\ne c}\rho_u(k)\right\}.
\end{equation}
\end{theorem}
\begin{proof}
The bound $A_k$ for every complex conjugate of $C_k$ follows both
from the character sum and by summing powers of the reciprocal
zeros and poles as in \cref{thm:recovery}. Set
$R(T)=\sum r_i T^i$ and $\mathcal E_Q(T)=\sum e_iT^i$. Suppose that
$C_i$ have already been determined in $L$ for $i<k$. Thus $r_i,e_i$
for $i<k$ can be recomputed \emph{exactly} in $L$. They are integral
at the places above $p$ by the closed point products, and the $r_i$
are algebraic integers. The two logarithmic derivatives give
\begin{align*}
 C_k&=-k r_k-\sum_{i=1}^{k-1}C_i r_{k-i},\\
 C_k&=-(1-Q^k)^n
 \left(k e_k+\sum_{i=1}^{k-1}\frac{C_i e_{k-i}}{(1-Q^i)^n}\right).
\end{align*}
The first equation specifies a coset of $k\mathcal O_L$ for $C_k$.
The second at $\mathfrak p$ specifies a coset modulo
$kp^{N_{k,\mathfrak p}}\mathcal O_{L,\mathfrak p}$.
Consequently the difference of two candidates is $k$ times an
algebraic integer divisible by
$\prod_{\mathfrak p\in\Sigma}\mathfrak p^{N_{k,\mathfrak p}}$.
This uses unramifiedness and includes $p\mid k$ with the full
valuation of $k$ counted exactly once. A nonzero difference would
have absolute norm at least the left side of \eqref{eq:r5btrace} and
at most its right side. The true sum exists and lies in a finite set
of lattice points by the same bounded-embedding argument as before.
This proves exact recovery of $C_k$ and completes the induction.

To reconstruct the fraction through degree $B$, use the two specified
degree bounds in Step~5 of the proof of \cref{thm:recovery}.
The matrix assertion follows from
\eqref{eq:r5err}, including the case of an empty level.
\end{proof}

\begin{corollary}[Uniformity over the characters and characteristic]\label{cor:r5buniform}
Use all places above $p$. For any single set of characters at one
of these places let
\[
 \mathfrak B_{j}=\sum_{c=0}^{a-1}\sum_{l\ge0}
  (j-w_c(l))_+(g_{c,l}-g_{c,l-1})
 \qquad(j\ge0).
\]
It suffices at that place to use cutoffs with
\[
                   w_c(s_c+1)>n+\mathfrak B_{n}+\log_p(2F).
\]
For fixed support polytopes both reduced degrees are bounded
independently of $p$, $a$ and all characters. One can take identical
cutoffs $s=O(a)$ at all places, with matrix dimensions $O((1+a)^n)$
and precision exponents $O(a)$ for computing the needed coefficients.
The constants depend only on the polytopes. The number of places,
and the cost of constructing the matrices and lifting in the
cyclotomic field, need not be uniformly bounded.
\end{corollary}
\begin{proof}
Since $f\#\Sigma=D$, choose
$N_{k,\mathfrak p}=\lfloor ank+\log_p(2F)\rfloor+1$.
Then \eqref{eq:r5btrace} follows from $A_k\le FQ^{nk}$.
At each place, the sum of the costs $\rho_u(k)$ with one replaced
by $\rho_c(k-1)$ is at least $ank-n-\mathfrak B_{n}$ by counting weight
deficits. This gives \eqref{eq:r5bcut}.

For explicit constants let $D_i$ be the width of the total polytope
in coordinate $i$, and put
\[
 G_l=\prod_{i=1}^n(1+(l+1)D_i),\qquad
 \mathfrak C_j=\sum_{l=0}^{2j-1}(j-\lfloor l/2\rfloor)G_l .
\]
Each shifted lattice count is bounded by $G_l$ using the coordinate
box, since all weights are at most one. Also $t_c(l)\le\lceil l/2\rceil$,
so $\mathfrak B_{j}\le a\mathfrak C_j$. Now
$\sum_c\rho_c(k)\ge a(n+1)k-\mathfrak B_{n+1}$, whence $M\le \mathfrak C_{n+1}$
in \cref{thm:recovery}. Thus $B=2^n \mathfrak C_{n+1}$ suffices, taking
equal upper bounds for the two degrees. Choose $s$ with
$\lfloor(s+1)/2\rfloor>n+a\mathfrak C_n+\log_2(2F)$. The bounds on matrix
size and precision follow from $G_s$ and the stated choice of $N$.
Matrix operations modulo $p^N$ can use monomial complements selected
modulo $p$ and polynomial arithmetic on the integral coefficients,
with their binomial constants obtained exactly before reduction.
\end{proof}

The same proof permits fewer places. If
$\gamma=D/(f\#\Sigma)$, the choice
$N_k=\lfloor\gamma(ank+\log_p(2F))\rfloor+1$ works with
$w_c(s_c+1)>\gamma n+B_{\gamma n}^*+\gamma\log_p(2F)$, where the
same formula for the deficit uses real weights.

\begin{example}[A smaller determinant for recovery]\label{ex:r5bsmall}
For $[0,2]$, $\theta=1$, $\beta=0$ and $p=Q=2$, the unbounded
weights are $\lceil l/2\rceil$ with $g_l=2l+1$. In
\cref{cor:r5separate} we have $M_1=6$ and $M_0=1$, giving $B=7$.
The least nonnegative exponents satisfying \eqref{eq:r5btrace} for
$1\le k\le7$ are
\[
                        3,\ 4,\ 4,\ 5,\ 6,\ 6,\ 7.
\]
The maximum on the right of \eqref{eq:r5bcut} is four.
Hence cutoff six, matrix size thirteen, suffices for exact recovery.
The larger size $133$ above used the uniform norm bound.
\end{example}

\begin{example}[Two places above three]\label{ex:r5btwoplaces}
Take $Q=9$, $i^2=-1$ in $\FF_9$, $f=x+1+i$, $\beta=0$,
$\theta=1/8$. Let $\zeta_8$ map to $[1+i]$. This is primitive since
$(1+i)^4=-1$ in $\FF_9$. The two places of $\QQ(\zeta_8)$ above
three are represented by exponents $v=1,5$, with Frobenius orbits
$\{1,3\},\{5,7\}$. In both copies $g_{c,l}=l$. At $v=1$ the
digits $(d_0,d_1)$ are $(1,0)$, giving $M_1=2$, $M_0=0$.
Use the resulting degree bounds $2,0$ at both places.
For $k=1,2$ the bounds $A_k$ are $18,162$.
Thus common precisions $4,5$ suffice in \eqref{eq:r5btrace},
compared with $7,10$ at just one place for the same bounds.
The cutoffs from \eqref{eq:r5bcut} are $(5,4)$ at $v=1$ and
$(3,3)$ at $v=5$, where the digits are $(2,1)$.

The program \file{places.py} constructs the four transition matrices
and lifts $C_1=9\zeta_8$ and $C_2=81\zeta_8^2$ in the power basis.
Indeed the maps to the two completions give an invertible matrix
modulo three by the Chinese remainder theorem. Each coordinate is
bounded by $A_k$ by Fourier inversion on the four odd exponents
modulo eight. Reducing the solution modulo $k3^{N_k}$ using
Newton's congruence and taking centred representatives suffices.
As an independent check, the unsigned sum for the full interval is
$-\zeta_8^r$, by translation in the nontrivial character sum.
The vertices contribute $(9^r-1)\zeta_8^r$ and zero.
Hence $R(T)=1-9\zeta_8T$.
\end{example}

\subsection{Four positive levels recover the ten-dimensional factor}
\label{ss:fourlevels}
For the rank-ten factor there is a short route to exact recovery.
The known weight gives an archimedean interval for each power sum.
After the earlier coefficients have been recovered, Newton's identities
supply a further congruence even at the last step, as in
Kedlaya's recovery argument for curves \cite[slide~11]{R5bKed}. We take $u_1$ as
an input, as in \cref{thm:digit}. For $\lift$ it can be evaluated over
the prime field by \eqref{eq:elliptictrace}.

\begin{theorem}[Exact recovery at fixed level]\label{thm:fourlevels}
For every good $p\ge11$ in the setting of \cref{thm:digit}, the five
coefficients of positive degree through degree five in
\[
                    p\det(1-(Z/p)A_4)\pmod {p^4}
\]
together with $u_1$ and the four quadratic signs at $p$ determine
$P_p$ exactly over $\ZZ$. The required matrix blocks, before removal
of a factor $p$ on the positive levels, can all be evaluated modulo
$p^5$. Their sizes are independent of $p$. No ordinarity is required.
\end{theorem}

\begin{proof}
\emph{Step 1. Precision after scaling.}
Use the notation of \cref{sec:digits}, in particular
$\mathcal E(T)=\exp(-\sum_{j\ge1}E_jT^j/j)$. Put
$D_k=[T^k]\mathcal E(T)$. For $1\le k\le5$ we claim
\begin{equation}\label{eq:fourprec}
 D_k\equiv [T^k]\det(1-TA_4)\pmod {p^{k+3}}.
\end{equation}
In \cref{thm:allorders} take a single
factor, weight $\theta=1/2$, base field $\FF_p$, trivial coordinate
character and $s_0=4$. Since $m=(p-1)/2\ge5$, all the shifts $t_0(l)$
for $l\le5$ are zero. At level $l\le4$, the input $f^{4-l}v$ in
\eqref{eq:r5operator} gives $v f^{m-l}$ times the
same truncated sum as in $\Psi_4$, before applying Cartier. Thus the
finite operator is exactly $A_4$. The sign in $E_j$ agrees with the
normalisation in \cref{thm:highmain} since replacing $(p^j-1)^3$ by
$(1-p^j)^3$ changes the sign. The interior dimensions are
\[
 d_i=(2i+1)^4-(2i)^4,\qquad (d_0,d_1,d_2,d_3,d_4)=(1,65,369,1105,2465).
\]
Indeed one entry must be zero and all entries lie between $0$ and
$2i$. Thus $\rho_0(k-1)=\max(0,k-2)$ and $w_0(5)=5$ in
\eqref{eq:r5err}. The error exponent $5+\max(0,k-2)$ is at least
$k+3$. The valuation bound \eqref{eq:r5val} is $k-1$ in this range,
so scaling by $p^{1-k}$ gives integral coefficients as asserted.

\emph{Step 2. Exact power sums.}
Let $w_k$ be the trace of the $k$-th power on the rank-ten factor.
Given $w_j$ for $1\le j<k$, compute $E_j$ exactly by
\eqref{eq:interiorfour}, with the quadratic signs raised to the
$j$-th power. The complementary traces satisfy
$u_j=u_1u_{j-1}-p^3u_{j-2}$ with $u_0=2$. Compute the earlier $D_j$
again at the new precision by the logarithmic derivative identity
\[
       D_0=1,\qquad jD_j=-\sum_{i=1}^j E_i D_{j-i}.
\]
Every denominator here is a unit at $p$. Now \eqref{eq:fourprec}
and this same identity at $j=k$ determine $E_k$ modulo $p^{k+3}$
using the term $D_0=1$. Solve \eqref{eq:interiorfour} for $w_k$
at that precision. The earlier integral coefficients $c_j$ of
$P_p$ are known from the earlier power sums. The equation
\[
              k c_k=-w_k-\sum_{i=1}^{k-1}c_{k-i}w_i
\]
determines $w_k$ modulo $k$ as well. The two congruences combine
to one modulo $k p^{k+3}$ since $p>k$.

By \cref{prop:inputs} the interval for $w_k$ has endpoints
$\pm10p^{3k/2}$. Its length is smaller than $kp^{k+3}$ whenever
$20<kp^{3-k/2}$, which holds for $k\le4$ and $p\ge11$, and for
$k=5$ and $p\ge17$. For the last step at $11,13$ we have one
additional bit. The split sum $T_{p^5}$ is even. Indeed modulo two
it counts tuples of product one avoiding two forbidden values in
each coordinate. By inclusion and exclusion, imposing forbidden
values in $j<4$ coordinates gives
$\binom4j2^j(p^5-1)^{3-j}$ tuples in the corresponding sum, an even
number. For $j=4$ the good row condition excludes every tuple.
The boundary correction to $\widetilde C_{p^5}$ is even since $e_1,e_3$
each sum four signs and $p^5+1$ is even. Thus $w_5\equiv u_5\bmod2$
by \eqref{eq:traceW}. The modulus $10p^8$ now exceeds $20p^{15/2}$.
Existence of the required integer follows from the geometric trace,
and uniqueness from the interval length. Induction recovers all
$c_k$ through $k=5$. Finally $c_{5+j}=p^{3j}c_{5-j}$ for $1\le j\le5$
by the symplectic similitude pairing.

\emph{Step 3. Rectangular blocks.}
On the direct sum of $V_i$ for $0\le i\le4$ define
$U_i:V_i\to V_4$ by multiplication by $f^{4-i}$. In the opposite
direction use $L_i:V_4\to V_i$ given by
\[
       L_i(v)=\binom{-1/2}{i}\mathcal C_p
                  \bigl(v f^{m-4}(f^p-f_p)^i\bigr).
\]
The ranges follow from the support calculation of \cref{thm:lower}.
With $U$ the block row and $L$ the block column we have $A_4=UL$.
The determinant of $1-TUL$ equals
that of $1-TLU$ by eliminating either identity block in the matrix
with diagonal identity blocks and off-diagonal blocks $TU,L$.
Writing $M_{ij}=L_iU_j$, let $H_{rj}:V_j\to V_r$ have entries
\[
               H_{rj}(u,v)=[z^{pu-v}]f^{m-j+pr}
\]
in the monomial bases. The binomial theorem and extraction of powers
of $f_p$ give
\[
 M_{ij}=\binom{-1/2}{i}
 \sum_{r=0}^i(-1)^{i-r}\binom ir
               \operatorname{mult}(f^{i-r})H_{rj}.
\]
The original formula for $L_i$ shows divisibility by $p^i$.
Separate the single level-zero coordinate and write
\[
      LU=\begin{pmatrix}a_0&r_0\\p b_0&p C_0\end{pmatrix}.
\]
All four blocks are integral. Schur complementation gives
\begin{equation}\label{eq:fourblocks}
 p\det(1-(Z/p)A_4)=\det(1-ZC_0)
    \bigl(p-a_0Z-Z^2r_0(1-ZC_0)^{-1}b_0\bigr).
\end{equation}
This also proves integrality in every degree on the left. In the
positive block row $i$ the entries of $b_0,C_0$ are divisible by
$p^{i-1}$. Compute $M_{ij}$ modulo $p^5$ before dividing once by $p$,
obtaining at least four digits in every block.

\emph{Step 4. Removing the largest blocks.}
Through degree five the determinant on the right is determined by
$\Tr(C_0^k)$ for $1\le k\le5$ by Newton's identities, and the last
term requires $r_0C_0^v b_0$ for $0\le v\le3$. For every trace
of length at least two and every such path, an occurrence of block
$(i,j)$ of $C_0$ costs at least $(i-1)+(j-1)$ powers of $p$.
Even if $i=j$, the two visits occur at distinct positions of the
product. Hence all blocks with $i+j>5$ may be omitted in these
products. A length-one trace requires separate treatment. By cyclicity
of rectangular traces,
\[
 \Tr(M_{ii})=\binom{-1/2}{i}
     \sum_{r=0}^i(-1)^{i-r}\binom ir
                 \sum_{u\ \text{in level }r}[z^{(p-1)u}]f^{m-r+pr}.
\]
Indeed moving multiplication by $f^{i-r}$ to the input of $H_{ri}$
changes its exponent $m-i+pr$ to $m-r+pr$. Thus the diagonal data
suffice for $\Tr(C_0)=p^{-1}\sum_{i=1}^4\Tr(M_{ii})$.
The remaining entries of $H_{rj}$ are sums along one diagonal of
products of four univariate coefficients, as in the calculation of
\cref{thm:digit}. This proves the asserted fixed-size reduction.
\end{proof}

\section{A filtration by separate pole orders}\label{sec:poles}
We first prove a bound without geometric conditions and then compute
the ranks from the divisors on a torus.

\subsection{A lattice for overlapping spaces}
We prove \cref{thm:poles}. All comparisons of ranks will take place in
characteristic zero. This matters when intersections of the divisors
change on reduction. Multiplying a numerator by $f_{i,c}$ gives the
inclusion $B_{c,\mathbf l}\subset B_{c,\mathbf l+\mathbf e_i}$ by
addition of polytopes. For $\mathbf H=(H,\ldots,H)$ the module
$B_{c,\mathbf H}$ is exactly $V_{c,H}$ divided by $F_c^H$, in the
notation of \cref{sec:higher}. Thus every finite sum of spaces can be
computed over a single denominator.

The formula $\vp(r!)=\sum_{\nu\ge1}\lfloor r/p^\nu\rfloor$ gives
$r-\vp(r!)\ge r(p-2)/(p-1)$, so $\omega_p$ is unbounded and its
minimum is computable by finite search. It equals $b$ for $b\le p-1$,
since $r\ge p$ implies $r-\vp(r!)>p-2$. This proves the assertion on
total order. In particular all ranks are finite and tend to infinity
by the diagonal boxes $B_{c,\mathbf H}$. Put
\[
 U_{c,s}=\sum_{W(\mathbf l)\le s} K B_{c,\mathbf l}.
\]
One cannot simply assume that arbitrary overlapping spaces admit a
common basis. To avoid that issue we use a lattice with varying
denominators and estimate independent columns over $K$.

For $l\ge0$ set
\[
 t_{i,c}(l)=\left\lceil(l-d_{i,c})/p\right\rceil,\qquad
 A_{i,c}(l)=\sum_{u=0}^{l-1}\vp(\theta_{i,c}+u),\qquad
 A_c(\mathbf l)=\sum_i A_{i,c}(l_i).
\]
In the sum only $u=d_{i,c}+pv$ contribute, and each such summand is
$1+\vp(\theta_{i,c+1}+v)$. Therefore, writing $t=t_{i,c}(l)$,
\begin{equation}\label{eq:polesrec}
 A_{i,c}(l)=t+A_{i,c+1}(t).
\end{equation}
Also $A_{i,c}(H)\le H/(p-1)+O(\log(H+2))$. Indeed the numerator
of $\theta_{i,c}+u$ over a fixed denominator is a positive integer of
size $O(H+1)$, and at most $H/p^\nu+1$ numerators are divisible by
$p^\nu$. The estimate follows on summing over the possible powers.

Use the full lattice
\[
 \mathcal L_{c,H}=
 \sum_{\mathbf0\le\mathbf l\le\mathbf H}p^{A_c(\mathbf l)}B_{c,\mathbf l}
 \ \subseteq B_{c,\mathbf H}.
\]
It is free since $\mathcal O$ is a discrete valuation ring, and contains
$p^{A_c(\mathbf H)} B_{c,\mathbf H}$. We transport the high operator
$A_{c,H}$ of \eqref{eq:r5first} to rational functions by the common
denominators on source and target. This preserves the cyclic determinant.

\subsection{Changing the shifts one at a time}
Consider a generator $p^{A_c(\mathbf l)}v/\prod_i f_{i,c}^{l_i}$,
where $v$ is an admissible monomial. Write $t_i=t_{i,c}(l_i)$,
$\theta'_i=\theta_{i,c+1}$, $d_i=d_{i,c}$, and use the symbols
$L_{i,c},h_{i,c},\mathcal C_c$ of \cref{sec:higher}. The desired terms
of its image, indexed by $\mathbf t\le\mathbf b\le\mathbf H$, are
\begin{equation}\label{eq:sepoperator}
 p^{A_c(\mathbf l)}
 \frac{\displaystyle\mathcal C_c\left(v
   \prod_i f_{i,c}^{d_i-l_i+pt_i}
   \binom{-\theta'_i-t_i}{b_i-t_i}L_{i,c}^{b_i-t_i}\right)}
 {\displaystyle\prod_i f_{i,c+1}^{b_i}} .
\end{equation}
The numerator has the required support, since for the $i$th polytope
\[
 \theta_{i,c}+l_i+d_i-l_i+pt_i+p(b_i-t_i)=p(\theta'_i+b_i).
\]
The interior condition is preserved and $\mathcal C_c$ imposes the
target shift. For $r=b_i-t_i$ the valuation available on this factor
after charging the target lattice is at least
\begin{align*}
 r+\vp\binom{-\theta'_i-t_i}{r}
       +A_{i,c}(l_i)-A_{i,c+1}(b_i)
 &=r-\vp(r!)+A_{i,c}(l_i)-A_{i,c+1}(t_i)\\
 &=b_i-\vp(r!)\ \ge\ \omega_p(b_i)
\end{align*}
by \eqref{eq:polesrec}. Consequently \eqref{eq:sepoperator} belongs to
$p^{W(\mathbf b)}\mathcal L_{c+1,H}$ and to $U_{c+1,W(\mathbf b)}$.

We bound the discrepancy with the high operator uniformly in the
generator. Before applying Cartier, take a single factor and suppress
its indices. On clearing the common denominator its polynomial is
\[
 P(u)=f^{d-l+pu}\sum_{r=0}^{H-u}
     \binom{-\theta'-u}{r}L^r h^{H-u-r}.
\]
The high operator uses $u=t_c(H)$, whereas \eqref{eq:sepoperator}
comes from $u=t_i\le t_c(H)$. For $t_i\le u<t_c(H)$,
Pascal's identity and $f^p=h+L$ give exactly
\[
 P(u)-P(u+1)= f^{d-l+pu}
      \binom{-\theta'-u-1}{H-u}L^{H-u}.
\]
This term has target order $H$ in that factor and is divisible by
$p^{H-u}$, since the binomial argument is $p$-integral. Expand the
product by replacing each $P(t_c(H))$ by $P(t_i)$ and its telescoping
correction. For an unchanged factor, extract the power of $h$ through
Cartier to recover its denominator and the nonnegative estimate above.
For a corrected factor we still have the same support calculation with
$b_i=H$, and the loss at the target is at most $A_{i,c+1}(H)$. Put
\[
 G_H=\min_{i,c}\bigl(H-t_c(H)-A_{i,c+1}(H)\bigr).
\]
This tends to infinity since $1-1/p-1/(p-1)>0$ for odd $p$. Thus for
large $H$ the high operator maps the chosen lattices into one another,
and the total error lies in $p^{G_H}\mathcal L_{c+1,H}$. Bounding only
the loss on the factors actually corrected is essential here.

\subsection{Counting independent columns}
Fix $N$ and take $H$ so large that $N_H$ in \eqref{eq:r5first} and
$G_H$ are at least $N$, and all retained boxes fit. Choose bases of
$\mathcal L_{c,H}$ among the displayed generators by choosing bases
modulo $p\mathcal L_{c,H}$ and lifting. On these basis vectors keep
only \eqref{eq:sepoperator} with $W(\mathbf b)\le s_{c+1}$. This
defines a linear map, with no requirement that different presentations
of a generator give the same truncation. Its image is in
$\mathcal L_{c+1,H}\cap U_{c+1,s_{c+1}}$. These intersections are
saturated submodules of their respective lattices and have ranks
$r_{c,s_c}$. Restricting all maps to them gives the asserted sizes and
preserves the determinant, as the induced endomorphism on the quotient
at the initial copy is zero. The construction uses only finite linear
algebra, with algebraic lifts available for exact rank tests.

By Cauchy--Binet, the degree-$k$ coefficient of the cyclic determinant
is a signed sum of products of $k$-rowed minors, one at each transition.
Expand each minor in its columns using \eqref{eq:sepoperator} and the
error. A product with an error is zero modulo $p^N$. In a nonzero minor
entering copy $c$, at most $r_{c,h}$ columns can have cost at most $h$,
since these projected columns come from $U_{c,h}$. Thus the sum of the
costs is at least $\eta_c(k)$. In the difference with the truncated
product at least one column at some copy $c$ costs $s_c+1$ or more.
The other $k-1$ independent columns there cost at least $\eta_c(k-1)$.
Together with \eqref{eq:r5first} this proves \eqref{eq:seperr}, and
letting $N$ increase proves \eqref{eq:sepval}.

For the rescaling, use
$\eta_c(k)\ge jk-\sum_{h<j}r_{c,h}$, obtained by adding the deficits
of the costs below $j$. Take $s_c=j$ and $d=\min_c r_{c,j}$. Through
degree $d$, $N\ge ajd+1$ suffices in \eqref{eq:seperr}, by using the
deficit estimate on $k-1$ at the distinguished copy. For each $k>d$
the determinant coefficient vanishes for \emph{every} choice of $N$,
so take $N\ge ajk+1$ to prove vanishing after scaling and reduction.
Finally $r_{c,0}=g_c$. The factorisation argument of \cref{cor:r5slope}
uses only this initial sum, the bound below one and polynomiality after
rescaling, now available for all the characters. This proves
\cref{thm:poles}.

\subsection{An unbounded cost at two}
At $p=2$ the factorial estimate alone does not tend to infinity.
We give the modification proving the assertion at two in \cref{thm:poles}.
Use $\lfloor A_c(\mathbf l)/3\rfloor$ instead of $A_c(\mathbf l)$
in the lattice and in the input of \eqref{eq:sepoperator}, rounding
once on the entire vector. To check the costs, first ignore rounding.
The valuation available is at least one third of the former weighted
bound plus two thirds of the unweighted bound. On a factor with
$r=b_i-t_i$ this is at least
\[
 \tfrac13(b_i-\vp(r!))+\tfrac23r\ \ge\ b_i/3 .
\]
For a corrected factor in the shift comparison the corresponding bound
is at least $H-t_c(H)-A_{i,c+1}(H)/3$, tending to infinity by
$1-1/2-1/3>0$. Rounding the two lattice exponents down loses strictly
less than one on the entire transition. Since all valuations are
integers, the cost is at least $\lfloor|\mathbf b|/3\rfloor$ for the
main terms, where $|\mathbf b|=\sum_i b_i$, and the errors still tend
uniformly to zero. This suffices for the same minor and rescaling
arguments. Here $r_{c,0}$ may exceed $g_c$.

\subsection{When the boxes admit simultaneous bases}
Call a family $e_{c,\nu}$ with labels $\mathbf l(\nu)$ simultaneous
if the elements with $\mathbf l(\nu)\le\mathbf b$ form an integral
basis of $B_{c,\mathbf b}$ for each $\mathbf b$. We allow a finite
unramified extension of the coefficient ring.

\begin{proposition}[Direct matrices]\label{prop:directpoles}
Given simultaneous bases, the cap $N$ can be omitted in
\eqref{eq:seperr} and the matrices computed directly on the retained
basis vectors. At \emph{every} prime, including $2$, the same assertions
and \eqref{eq:sepval} hold with the copy-dependent costs
\[
 W_c^\circ(\mathbf l)=\sum_i(l_i-t_{i,c}(l_i))
\]
in place of $W$, recomputing the ranks and lists accordingly.
\end{proposition}
\begin{proof}
The $e_{c,\nu}$ in the box $\mathbf H$, multiplied by
$p^{A_c(\mathbf l(\nu))}$ (with the modified exponent at $2$), form a basis of $\mathcal L_{c,H}$ by
monotonicity. Choose this basis in the proof above. The numerator $v$
of $e_{c,\nu}$ is now a polynomial, so use linearity in $v$. Retain
$W(\mathbf l(\nu))\le s_c$ on the source and $W(\mathbf b)\le s_{c+1}$
in \eqref{eq:sepoperator}. Expand the latter in the target basis.
The retained matrix no longer involves $H$ or $N$, so the cap disappears.

For the second assertion work with the unscaled bases, omitting
$p^{A_c(\mathbf l)}$ in \eqref{eq:sepoperator}. The shift comparison
now loses no target powers and the error tends uniformly to zero.
A term with input label $\mathbf l$ and output basis label
$\mathbf u\le\mathbf b$ costs at least $|\mathbf b|-\sum_i t_{i,c}(l_i)$.
In the permutation expansion of a product of minors, the output labels
entering any copy coincide as a multiset with the input labels leaving
it. Thus the sum of these lower bounds is the sum, over all terms
entering all copies $c$, of
\[
 |\mathbf b|-\sum_i t_{i,c}(u_i)
           \ \ge\ W_c^\circ(\mathbf b)\ \ge\ W_c^\circ(\mathbf u).
\]
The first inequality uses monotonicity of $t_{i,c}$, the second that
of $l-t_{i,c}(l)$. The output labels here count basis elements with
multiplicity, even when different elements have the same label.
Their costs give the same list argument, with a cost of at least
$s_c+1$ for a discarded term. Each $l-t_{i,c}(l)$ tends to infinity,
so these truncations are finite also for $p=2$.
\end{proof}

\subsection{Proof of the rank formula for toric arrangements}
Use the notation and hypotheses of \cref{thm:arrangement}.
\begin{proof}
\emph{Step 1. Counting the whole box.}
Put $Z_{c,\mathbf b}=Z_c+\sum_i b_i\Delta_i$.
The number of shifted lattice points of its interior is
\begin{equation}\label{eq:arbox}
 \sum_{S\ {\rm independent}} q_c(S)\,\mu_S\prod_{i\in S}D_i b_i .
\end{equation}
Indeed add the segments $[0,D_i b_i a_i]$ successively. Along the
primitive direction of $a_i$, each fibre over the interior of the
projection is an open interval of positive length. Its upper endpoint
increases by $D_i b_i$ times the content of $a_i$, adding exactly that
many points of the translated one-dimensional lattice, even when an
endpoint is a lattice point. Outside this projected interior there are
no interior points. The projection of the interior is the interior of
the projection, as follows by taking a ray from the image of an interior
point and lifting a point slightly farther along that ray. Thus the
increment is this integer times the count for the projected body.
Iterate on the remaining segments in the quotient. A zero projected
direction contributes zero increment. The successive contents multiply
to $\mu_S$, by the index formula along the flag of saturated sublattices
obtained by adjoining the chosen vectors one by one. This proves
\eqref{eq:arbox} without an integrality requirement on $Z_c$.

\emph{Step 2. Lifting the exponents.}
For independent $S$ and $l_i\ge1$ on $S$, zero elsewhere, choose a
parameter $\lambda_i$ for each $i\in S$. For each of the $q_c(S)$
projected points choose its $\mu_S$ lifts modulo $\sum_{i\in S}\ZZ a_i$
in $\beta_c+M$. We can represent each lift by $v$ in the interior of
\[
 Z_c+\sum_{i\in S}[0,l_i a_i].
\]
In fact choose a real interior lift in $Z_c$ of the projected point.
The difference to any specified lattice lift is a real combination of
the $a_i$ for $i\in S$. Adding integer multiples puts all coefficients
in $[0,1)$, as required. Use the fractions
\[
                x^v \prod_{i\in S}(1-\lambda_i x^{a_i})^{-l_i}.
\]
Clearing the denominator of $B_{c,\mathbf l}$ adds support in
$\sum_{i\in S}[0,(D_i-1)l_i a_i]$, proving membership. Their number
for $\mathbf l\le\mathbf b$ equals \eqref{eq:arbox}.

\emph{Step 3. Linear independence.}
Remove $x^{\beta_c}$ and work over an algebraic closure of the residue
field. In a putative nonzero relation choose a support $S$ maximal
under inclusion, a parameter choice on it, and a componentwise maximal
vector of orders occurring for this choice. On the intersection of the
selected divisors the equations are independent local parameters at
the generic points of all components. Indeed Smith normal form exhibits
the intersection as a translate of the kernel of a monomial map with
invariant factors of product $\mu_S$, prime to the characteristic.
Other divisors are units there, by the intersection hypothesis and the
fact that an additional independent direction is nonconstant on each
component. At each such generic point take the Laurent coefficient with
the selected negative orders in all parameters, equivalently expand in
the completed local ring and invert the parameters. A term missing a
pole or having a lower order in any selected direction cannot contribute.
By maximality only the chosen terms remain, with numerators restricted
to the intersection.

Those numerators are independent on the union of the components. Indeed,
after translating by a point of the intersection, its coordinate ring
is the group algebra of $M/\sum_{i\in S}\ZZ a_i$, by the defining
monomial equations. It is reduced by the same prime-to-$p$ condition,
and the chosen exponents, after the common shift, represent distinct
classes. Hence the coefficients vanish, a contradiction. The rank count
and reduction now give simultaneous integral bases and \eqref{eq:arrank}.

In characteristic zero the same argument over an algebraic closure of
$K$ proves the rank formula without a restriction on the indices.
Extension of scalars preserves ranks. If desired, lift coefficients
in each row generically while preserving reduction and the indicated
segments. Repeated roots and dependent intersections exclude only a
finite union of proper algebraic sets, since one can choose all roots
independently and each minimal dependence imposes a monomial equality.
The prescribed residue classes are Zariski dense. In this situation
\cref{thm:poles} still applies, but the direct integral matrices are
not asserted by this argument.
\end{proof}

\subsection{The product-one torus}
Take $m\ge2$ variables $z_i$ with $\prod_i z_i=1$. In each row let
\[
 f_i(z_i)=\prod_{\lambda\in L_i}(1-\lambda z_i),\qquad D_i=\#L_i\ge1 .
\]
Assume all parameters are units, distinct modulo $p$ within each row,
and that $\prod_i\lambda_i\not\equiv1\pmod p$ for every choice of one
parameter per row. These conditions say that the divisors in any row
are disjoint and no selection from all rows has a common point on the
special fibre. Use the same conditions after an unramified splitting
extension, with parameters at copy $c$ obtained from the factors of
$f_{i,c}$. Take $\beta_c=0$ and assume $h_{i,c}^*=D_i\theta_{i,c}$ is
an integer at every copy. Write $h_i^*=h_{i,c}^*$ temporarily.

\begin{theorem}[Rank from the intersections of the rows]\label{thm:rowrank}
These boxes admit simultaneous bases. For odd $p$ and $0\le s\le p-2$,
\begin{equation}\label{eq:rowrank}
 r_{c,s}=\sum_{S\subsetneq\{1,\ldots,m\}}
 \binom{s}{|S|}\prod_{i\in S}D_i
 \left(\prod_{i\notin S}h_i^*-\prod_{i\notin S}(h_i^*-1)\right).
\end{equation}
For higher cutoffs or the second cost of \cref{prop:directpoles},
replace the binomial by the number of vectors of cost at most $s$
with support exactly $S$.
\end{theorem}
\begin{proof}
The lattice is $\ZZ^m/\ZZ(1,\ldots,1)$. Every proper subset of the
row directions is independent and saturated. The unique minimal
dependence uses all rows. After quotienting by $S$ the same description
holds on the complementary indices. A class in the projected interior
of $Z_c$ has a unique representative $v$ of minimum zero satisfying
$0\le v_i<h_i^*$ on those indices. Indeed a simultaneous real translation
puts it in the open box precisely under these upper bounds. Thus $q_c(S)$
is the difference of products in \eqref{eq:rowrank}.
For the lifts in Step 2 of \cref{thm:arrangement} one can simply use
zero on the selected indices, since the upper bounds on those coordinates
are positive. The resulting basis consists of
\[
 \prod_{i\in S}(1-\lambda_i z_i)^{-l_i}
       \prod_{i\notin S}z_i^{v_i}.
\]
Finally positive orders on $S$ of sum at most $s$ are counted by
$\binom{s}{|S|}$. Apply \eqref{eq:arrank}.
\end{proof}

\begin{corollary}[Four quadratic rows]\label{cor:smallfour}
Under the row hypotheses with $m=4$, $D_i=2$, $\theta_{i,c}=1/2$ and
$p\ge11$, the dimensions for total orders $0$ through $4$ are
$1,9,41,129,305$. Over the prime field, under the arithmetic hypotheses
of \cref{thm:fourlevels}, the matrix of order four in
\cref{prop:directpoles} can replace $A_4$ there. At order one the
nine-dimensional matrix gives the same scaled reduction in every
degree as the $65$-dimensional matrix of \cref{cor:r5collapse}.
\end{corollary}
\begin{proof}
In general $m$ quadratic rows with these characters have rank
$\sum_{j=0}^{m-1}2^j\binom mj\binom sj$ for $s\le p-2$.
Here $\eta_0(k-1)=\max(0,k-2)$ for $1\le k\le5$.
Thus \eqref{eq:seperr} without a cap at $s=4$ gives precision at least
$k+3$, as required by \eqref{eq:fourprec}. At $s=1$ use the rescaling
with $B^*_1=1$. At the retained orders, $A_{i,0}(l)=0$ since $p\ge11$, so the
direct matrix uses the unscaled simultaneous basis.
\end{proof}

\subsection{A precision test for a known pure factor}
The same ranks can be used with the conjugate-place argument of
\cref{thm:r5btrace}, replacing $w_c(s_c+1)$ by $s_c+1$ and $\rho_c$ by
$\eta_c$ in \eqref{eq:r5bcut}, and taking $N$ at least the maximum
requested precision. The proof only uses the available digits.
When a particular factor is isolated there is a shorter criterion.

\begin{corollary}\label{cor:purepoles}
Suppose $C_k=\epsilon\,\Tr(F^k)+u_k$ for $1\le k\le g$, with known
$\epsilon\in\{1,-1\}$ and known $u_k$ in the coefficient field.
Suppose $\det(1-TF)\in\ZZ[T]$ has degree $2g$, its last $g$ coefficients
are determined by its first $g$ via a known functional equation, and
its reciprocal roots have complex absolute value $Q^{w/2}$. At one
place write $N_k$ for the right side of \eqref{eq:seperr}, with the cap
omitted when justified. A sufficient condition for exact recovery is
\[
                    k p^{N_k}>4g Q^{wk/2}\qquad(1\le k\le g).
\]
\end{corollary}
\begin{proof}
Given the earlier traces, recompute the earlier exterior coefficients
of both series exactly. By the logarithmic derivative of $\mathcal E_Q$,
two candidates for the trace differ by a multiple of $k p^{N_k}$ in
the local integer ring, since $(1-Q^k)^n$ is a unit. Newton's identities
for the integral factor give divisibility by $k$ in $\ZZ$. Hence their
difference is in $k p^{N_k}\ZZ$, even for $p\mid k$. Its absolute value
is at most $4g Q^{wk/2}$. Uniqueness and the recursion follow.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 block/.style={draw=black!65,rounded corners=2pt,align=center,font=\footnotesize,
 text width=32mm,minimum height=11mm,inner sep=2pt},
 flowarrow/.style={-{Stealth[length=1.6mm]},draw=black!75}]
\node[block] (a) at (0,0) {Weighted lattices\\\eqref{eq:polesrec}};
\node[block] (b) at (4.25,0) {Independent columns\\\eqref{eq:seperr}};
\node[block] (c) at (8.5,0) {Known pure factor\\\cref{cor:purepoles}};
\node[block,fill=black!5] (d) at (0,-1.7) {Intersections\\\eqref{eq:arrank}};
\node[block,fill=black!5] (e) at (4.25,-1.7) {Direct matrices\\\cref{prop:directpoles}};
\node[block,fill=black!5] (f) at (8.5,-1.7) {Four rows\\sizes $9$ and $305$};
\draw[flowarrow] (a)--(b);
\draw[flowarrow] (b)--(c);
\draw[flowarrow] (b)--(e);
\draw[flowarrow] (d)--(e);
\draw[flowarrow] (e)--(f);
\draw[flowarrow] (c)--(f);
\end{tikzpicture}
\caption{The precision bound applies to products at every prime.
The lower row uses the geometry to construct a simultaneous basis.}
\label{fig:arrangement}
\end{figure}

\section{A uniform pole bound and nonreduced intersections}\label{sec:sharp}
We return to arbitrary mixed characters over $\FF_Q$. A uniform
improvement of the precision estimate is possible before imposing
any conditions on the divisors. We then give an integral basis
criterion for arrangements, where the resulting ranks are explicit.

The separate estimates for the ranks and for the costs of the
columns enter the same minor calculation.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.9cm,y=-1.63cm,>={Stealth[length=1.85mm]},
 cell/.style={draw,rounded corners=2pt,align=center,text width=30mm,
 minimum height=10mm,inner sep=2pt,font=\scriptsize},
 ext/.style={cell,draw=citeblue,dashed},
 hyp/.style={cell,densely dotted,thick},
 major/.style={cell,very thick,fill=black!5}]
\node[cell] (box) at (0,0) {Box count \eqref{eq:arbox}\\and \cref{lem:arrcolon}};
\node[cell] (op) at (1,0) {High comparison\\\eqref{eq:r5first}, \eqref{eq:sepoperator}};
\node[cell] (carry) at (2,0) {Carry and error\\\cref{lem:potential,lem:taper}};
\node[major] (o) at (0,1) {Integral bases\\\cref{thm:nilarr}};
\node[major] (n) at (1,1) {Pole precision\\\cref{thm:allcost}};
\node[cell] (product) at (2,1) {Closed points\\\eqref{eq:rinvert}, \cref{cor:r5slope}};
\node[cell] (ranks) at (0,2) {Explicit ranks\\\cref{cor:costtwo}};
\node[major] (p) at (1,2) {Rational slopes\\\cref{thm:commonminor}};
\node[cell] (family) at (1,3) {Sharp face sums\\\cref{cor:hermitian}};
\draw[->] (box)--(o);
\draw[->] (op)--(n);
\draw[->] (carry)--(n);
\draw[->] (o)--(ranks);
\draw[->] (n)--(ranks);
\draw[->] (n)--(p);
\draw[->] (product)--(p);
\draw[->] (p)--(family);
\end{tikzpicture}
\caption{The uniform bound and its applications. The thick boxes state main results.}
\label{fig:sharp}
\end{figure}

\subsection{Iterating the pole shift}
We suppress the index of one factor and continue $c$ periodically.
Let $t_c(l)=\lceil(l-d_c)/p\rceil$ be its own shift as in
\eqref{eq:polesrec}. For this subsection it is independent of the
other factors. Define
\[
 T_{c,0}(l)=l,\qquad T_{c,j+1}(l)=t_{c+j}(T_{c,j}(l)),\qquad
 D_{c,j}=p^j\theta_{c+j}-\theta_c .
\]
Since $d_c=p\theta_{c+1}-\theta_c$ is a digit, $D_{c,j}$ is an integer
in $[0,p^j-1]$. Iterating integer division gives
\begin{equation}\label{eq:poleseq}
 T_{c,j}(l)=\left\lceil\frac{l-D_{c,j}}{p^j}\right\rceil
 =\left\lfloor\frac{l+p^j-1-D_{c,j}}{p^j}\right\rfloor.
\end{equation}
Indeed $D_{c,j+1}=D_{c,j}+p^j d_{c+j}$ and rounding up before a
further division by $p$ leaves the final ceiling unchanged. These
integers are nonnegative and are zero as soon as
$p^j\min_c\theta_c\ge l+1$. Define
\begin{equation}\label{eq:polescale}
 \mathfrak J_c(l)=\sum_{j\ge0}\lfloor T_{c,j}(l)/p\rfloor,\qquad
 \lambda_c(l)=\sum_{j\ge1} \kappa_p(T_{c,j}(l)).
\end{equation}
Both functions are nondecreasing, finite and zero at zero.

\begin{lemma}[The cost of one transition]\label{lem:potential}
For $t=t_c(l)$, $b\ge t$ and $r=b-t$ one has
\begin{align}
 \lambda_c(l)&=t+\lambda_{c+1}(t)-\lfloor t/p\rfloor
               =l/p+O(\log(l+2)),\label{eq:polescalegrowth}\\
 r+\vp\binom{-\theta_{c+1}-t}{r}+\lambda_c(l)-\lambda_{c+1}(b)
 &=\kappa_p(b)+\mathfrak J_{c+1}(b)-\mathfrak J_{c+1}(t)-\vp(r!)
 \ \ge\ \kappa_p(b).\label{eq:polecarry}
\end{align}
The implied constant can be chosen uniformly on the finite orbit.
\end{lemma}
\begin{proof}
The recursion in \eqref{eq:polescalegrowth} follows by removing the
first summand. By \eqref{eq:polesrec},
$A_c(l)=\sum_{j\ge1}T_{c,j}(l)$, so
\[
 \lambda_c(l)=A_c(l)-\mathfrak J_c(l)+\lfloor l/p\rfloor,\qquad
 A_c(l)-\mathfrak J_c(l)
 =\sum_{j\ge0}\bigl(T_{c,j+1}(l)-\lfloor T_{c,j}(l)/p\rfloor\bigr).
\]
Each difference is zero or one and there are $O(\log(l+2))$
possibly nonzero summands. This proves the growth estimate.
The binomial has valuation
$A_{c+1}(b)-A_{c+1}(t)-\vp(r!)$. Substituting
$\lambda_c(l)=t+A_{c+1}(t)-\mathfrak J_{c+1}(t)$ gives the equality in
\eqref{eq:polecarry}. By \eqref{eq:poleseq} the $j$th summand of
$\mathfrak J_{c+1}(x)$ has the form $\lfloor(x+e)/p^{j+1}\rfloor$ with $e$
independent of $x$. Its increment from $t$ to $b$ is at least
$\lfloor r/p^{j+1}\rfloor$. Summation gives $\vp(r!)$ as required.
\end{proof}

For odd $p$ we have $\kappa_p(b)\ge b-\vp(b!)\ge\omega_p(b)$.
Also $\kappa_p(b)\ge b-t_c(b)$ in every copy at every prime, and
$\kappa_2(b)=\lceil b/2\rceil$. The resulting ranks for a fixed threshold
can only decrease compared with the earlier costs. In particular the
new lower bounds for the valuations of the coefficients can only
increase.

\subsection{Controlling the high operator at two}
There is one additional issue. If $p=2$, the estimate
$H-t_c(H)-\lambda_{c+1}(H)$ for a shift correction need not grow.
We modify the lattice at large orders while fixing every requested
finite set of terms.

\begin{lemma}\label{lem:taper}
Fix $N\ge1$ and a finite set of orders. For all sufficiently large
integers $L$, put
\[
 \lambda_c^{[L]}(l)=\lambda_c(l)-
        \left\lfloor\frac{\max(0,\lambda_c(l)-L)}4\right\rfloor .
\]
These exponents are nonnegative, nondecreasing and unchanged on the
specified orders. Replacing $\lambda$ by $\lambda^{[L]}$ on the left
of \eqref{eq:polecarry} preserves the lower bound $\min(\kappa_p(b),N)$.
For fixed $L$ one has, uniformly over the orbit,
\[
 H-\lceil H/p\rceil-\lambda_{c+1}^{[L]}(H)
 \ \ge\ (1-7/(4p))H-O_L(\log(H+2)).
\]
\end{lemma}
\begin{proof}
Only a reduction in the source exponent can weaken the estimate.
That reduction is at most $\lambda_c(l)/4$. Since $l\le pb+p-1$,
\eqref{eq:polescalegrowth} gives $\lambda_c(l)\le b+O(\log(b+2))$.
Thus the modified left side is at least
$b/4-O(\log(b+2))$, independently of $L$. Above a fixed threshold
in $b$ this is at least $N$. Below that threshold $l$ belongs to
a finite set, so we can take $L$ large enough to leave it and all
specified orders unchanged. Monotonicity follows since increasing
$\lambda_c$ by one increases the subtracted integer by at most one.
Finally $\lambda^{[L]}_{c+1}(H)\le 3\lambda_{c+1}(H)/4+L/4+1$.
This gives the last estimate, whose linear coefficient is positive
also at $p=2$.
\end{proof}

\begin{proof}[Proof of \cref{thm:allcost}]
Restore the factor indices. For given $N$ and $s_c$ take $L$ as in
\cref{lem:taper}, the same for all factors, leaving unchanged all
coordinates of the retained labels in every copy. This is a finite
set since $\kappa_p(b)\ge b/2$. In place of $\mathcal L_{c,H}$ use
\[
 \mathcal L^{[L]}_{c,H}=
 \sum_{\mathbf0\le\mathbf l\le\mathbf H}
 p^{\sum_i\lambda^{[L]}_{i,c}(l_i)} B_{c,\mathbf l}.
\]
This is a full lattice by the diagonal box. Use the same new source
exponent in \eqref{eq:sepoperator}. For a term of order $\mathbf b$
the target divisibility in this lattice is at least
\[
 \sum_i\min(\kappa_p(b_i),N)\ \ge\ \min(W^*(\mathbf b),N).
\]
Here each $L_{i,c}$ in \eqref{eq:sepoperator} contributes a factor
of $p$ and the remaining scalar calculation is \cref{lem:taper}.

In the shift comparison of \cref{sec:poles}, the common high shift
is at most $\lceil H/p\rceil$. A corrected factor thus contributes
at least $H-\lceil H/p\rceil-\lambda^{[L]}_{i,c+1}(H)$ powers
of $p$, ignoring the nonnegative source exponent on that factor.
Uncorrected factors give nonnegative costs as just proved.
Take $H$ large after $L$ so that every correction costs at least $N$,
$N_H\ge N$ in \eqref{eq:r5first}, and every retained box fits.
The high operators then preserve the new lattices.

Choose bases from the generators of these lattices and truncate on
each basis vector by $W^*(\mathbf b)\le s_{c+1}$ as in
\cref{sec:poles}. The image at copy $c$ belongs to the intersection
of its lattice with the span of the boxes of cost at most $s_c$.
This intersection is saturated of rank $r_{c,s_c}$. Restricting to
these intersections preserves the cyclic determinant. In each minor
of the full matrices we can ignore corrections and terms of cost at
least $N$ modulo $p^N$. For the remaining independent columns entering
copy $c$, at most $r_{c,h}$ have cost at most $h$, since they lie
in the span defining that rank. Their total cost for a minor of
order $k$ is at least $\eta_c(k)$. If one of these terms was
discarded, the cost at that copy is at least
$s_c+1+\eta_c(k-1)$. Cauchy--Binet and \eqref{eq:r5first} now give
\eqref{eq:seperr} and, by allowing $N$ to grow, \eqref{eq:sepval}.

The same deficit inequality
$\eta_c(k)\ge jk-\sum_{h<j} r_{c,h}$ proves the rescaling assertion
as in \cref{sec:poles}. Only the zero label has cost zero, so
$B_1^*=\sum_c g_c$. This is exactly the exponent used in the
factorisation proof of \cref{cor:r5slope}, including at two.

In fact the precision cap can be removed even for overlapping boxes.
Write $M(k)$ for the right side of \eqref{eq:seperr} without $N$,
and put $d=\min_c r_{c,s_c}$. Construct the matrices once with
\[
 N\ge\max\bigl(\{1\}\cup\{M(k):1\le k\le d\}\bigr).
\]
This gives the uncapped bound through degree $d$. Beyond degree $d$
the determinant coefficient is zero for every choice of $N$,
since a minor of the requested size cannot pass through the
smallest copy. For each such $k$ take a fresh precision at least
$M(k)$ to prove the bound on $\mathcal E_Q$ itself. Hence it holds
for the original matrices in all degrees. This reasoning applies
also to the costs of \cref{thm:poles}.

With simultaneous bases their scalings by the new exponents are
bases of the lattices by monotonicity. Retained terms expand only
in retained target labels. The truncated maps on the retained
basis vectors therefore use the original $\lambda$ on both ends,
independently of $L,H,N$. The same determinant satisfies the
precision statement for every $N$, which removes the cap.
\end{proof}

\subsection{What can be obtained by scalar rescaling}
The pointwise comparison has a sharp limitation already for one
untwisted factor. It does not concern possible cancellations among
different terms of a Cartier matrix.

\begin{proposition}\label{prop:optimalcost}
Suppose a cost function $D$ on nonnegative integers works uniformly
for the termwise scalar estimate of \eqref{eq:polecarry}. More
precisely, require at least that for the single copy $\theta=1$
there is a function $\zeta$ with real values such that, whenever
$t=\lfloor l/p\rfloor$ and $b\ge t$,
\[
 b-t+\vp\binom bt+\zeta(l)-\zeta(b)\ge D(b).
\]
If $D(b)\ge \kappa_p(b)$ for all $b$, then $D=\kappa_p$ and
$\zeta(b)-\zeta(0)=\lfloor b/p\rfloor$.
\end{proposition}
\begin{proof}
Take $l=0$ to obtain $\zeta(b)-\zeta(0)\le b-D(b)\le\lfloor b/p\rfloor$.
For the reverse bound take successive sources $b,\lfloor b/p\rfloor,
\lfloor b/p^2\rfloor,\ldots$ and each target equal to the next source,
ending at zero. Here the binomial is one and the resulting lower
bound for $\zeta(b)-\zeta(0)$ is at least
$\sum_{j\ge1}\kappa_p(\lfloor b/p^j\rfloor)=\lfloor b/p\rfloor$
by telescoping. Thus both upper inequalities are equalities.
\end{proof}

\subsection{Intersections with multiplicity}
The definition of a simultaneous basis is the one preceding
\cref{prop:directpoles}. We work at one copy and suppress $c$ on
the factors. The following observation avoids any smoothness
assumption on a stratum.

\begin{lemma}\label{lem:arrcolon}
Let $k$ be a field and $R=k[M]$. For an independent subset $S$
write $y_i=x^{a_i}$ and $f_i=F_i(y_i)$, with both end coefficients of
$F_i$ nonzero. For every integer $h\ge0$,
\begin{equation}\label{eq:arrcolon}
 \bigl((f_i^{h+1}:i\in S):(\textstyle\prod_{i\in S}f_i)^h\bigr)
 =(f_i:i\in S)
\end{equation}
as ideals of $R$, and likewise in any localisation of $R$.
If there are no common geometric zeros for any dependent subfamily,
the map
\[
 R/(f_i:i\in S)\ \longrightarrow\
 R[(\textstyle\prod_{j\notin S}f_j)^{-1}]/(f_i:i\in S)
\]
is injective.
\end{lemma}
\begin{proof}
The ring $R$ is free over $A=k[y_i^{\pm1}:i\in S]$ on monomials
representing the classes of $M/\sum_{i\in S}\ZZ a_i$. Indeed all
exponents in a given class have unique expressions relative to its
representative, by independence. In $k[y_i^{\pm1}]$ multiplication
by $f_i^h$ takes the quotient by $f_i$ injectively to the quotient
by $f_i^{h+1}$ by cancellation. Tensor these injections over $k$,
extend by freeness to $R$, and localise. The resulting injection
is precisely the colon identity \eqref{eq:arrcolon}.

For $j\notin S$ with $S\cup\{j\}$ dependent, $f_j$ is a unit in
the first quotient by the weak Nullstellensatz after extending to
an algebraic closure. The unit property descends by faithful
flatness. Otherwise take an integral linear form on $M$ vanishing
on the $a_i$ for $i\in S$ and positive on $a_j$. It grades the
quotient. The leading homogeneous term of $f_j$ is a nonzero scalar
times a unit monomial, so multiplication preserves nonvanishing of
the highest homogeneous part of every nonzero element. Thus in both
cases $f_j$ is a nonzero divisor, proving injectivity.
\end{proof}

\begin{proof}[Proof of \cref{thm:nilarr}]
First assume the incidence condition on the special fibre.
For every $\mathbf l$ with independent support $S$, choose the
$q_c(S)\mu_S$ representatives $v$ as in Step 2 of the proof of
\cref{thm:arrangement}. More explicitly they represent distinct
classes modulo $\sum_{i\in S}\ZZ a_i$ in the shifted lattice and
can be written $v=z+\sum_{i\in S}u_i a_i$ with
$z\in\inter Z_c$ and $0\le u_i<1$. Use the fractions
\begin{equation}\label{eq:nonredbasis}
 \frac{x^{v+\sum_{i\in S}j_i a_i}}
      {\prod_{i\in S} f_i^{l_i}},
 \qquad 0\le j_i<D_i\quad(i\in S).
\end{equation}
These belong to the indicated box since $u_i+j_i<D_i\le l_iD_i$.
For the empty support take the ordinary shifted interior monomials.
In any box $\mathbf b$ their total number for $\mathbf l\le\mathbf b$
is \eqref{eq:arbox}, a count independent of the coefficients.

To prove independence remove the common monomial $x^{\beta_c}$ and
reduce over the residue field $k$. We use the same symbols for the
reductions. For a fixed label $\mathbf l$ the numerators in
\eqref{eq:nonredbasis} are independent modulo $(f_i:i\in S)$ in
$R=k[M]$. In fact the corresponding classes $v-\beta_c$ occur in
distinct free summands over $A$ from \cref{lem:arrcolon}. Within each
summand the monomials $\prod_i y_i^{j_i}$ form a basis modulo these
equations, by division in each variable and the invertible constant
coefficients. This calculation retains all multiplicities.

In a finite nontrivial relation take a componentwise maximal
$\mathbf l$ occurring with nonzero coefficients, and write $U$ for
the corresponding numerator combination. If $\mathbf l=0$ only
ordinary monomials occur, giving a contradiction. Otherwise localise
$R$ by inverting all factors outside $S$, obtaining $R'$. Multiply
the relation by $\prod_{i\in S} f_i^{l_i+h}$, with $h$ sufficiently
large to clear every remaining denominator in $R'$. Each other label
has smaller order at some $i\in S$ and hence contributes a multiple
of $f_i^{h+1}$. Thus
\[
 U(\textstyle\prod_{i\in S} f_i)^h\in(f_i^{h+1}:i\in S)R'.
\]
By both assertions of \cref{lem:arrcolon}, $U$ vanishes modulo
$(f_i:i\in S)$ in $R$. This contradicts the independence just
proved. Each box reduces faithfully to its numerator space after
clearing its common denominator, since the reductions of its
denominator factors are nonzero. The count and Nakayama's lemma
therefore give a simultaneous basis over $\mathcal O$.

Conversely, in any simultaneous basis the multiplicity of a label
$\mathbf l$ is forced by the box ranks. Take a backward difference
of \eqref{eq:arbox} in each positive coordinate of $\mathbf l$ and
evaluate at $\mathbf l$. Every term vanishes unless its index set
is exactly $\supp(\mathbf l)$. In particular no dependent support
occurs. If a dependent set $D$ has a common geometric zero $P$ on
the special fibre, choose $H\ge1$ large enough that the diagonal
box has at least one interior numerator monomial. Such an $H$
exists since the directions span $M_\QQ$. Clear the denominator
$\prod_i f_i^H$ of this box. Each basis vector has order zero at
some $i\in D$ and its cleared numerator is divisible by $f_i^H$.
After removing the common shift all these reductions vanish at $P$,
whereas a Laurent monomial is nonzero there. This contradicts the
basis property, also after any unramified extension.

Finally the span at a given cost is the span of the basis elements
whose labels have at most that cost, by monotonicity. Counting them
gives \eqref{eq:arrank}. The independence proof over the field $K$
itself proves the last assertion using only the incidence condition
on the generic fibre.
\end{proof}

\subsection{Explicit ranks, including at two}
Put
\[
 P_c(X)=\sum_{S\ {\rm independent}}
 q_c(S)\mu_S\left(\prod_{i\in S}D_i\right)X^{|S|}.
\]
Here $P_c$ is a counting polynomial independent of the pole cutoff.
It contains the entire rank calculation for \eqref{eq:allcost}.

\begin{corollary}\label{cor:costtwo}
Under the rank hypotheses of \cref{thm:nilarr}, with the cost $W^*$,
\begin{equation}\label{eq:polegenerating}
 \sum_{s\ge0}r_{c,s}X^s=
 \frac1{1-X}P_c\left(
 \frac{\sum_{u=1}^{p-2}X^u+2X^{p-1}}{1-X^{p-1}}\right).
\end{equation}
In particular, at $p=2$,
\[
 r_{c,s}=\sum_{S\ {\rm independent}} q_c(S)\mu_S
                  \binom{s}{|S|}\prod_{i\in S}(2D_i).
\]
If the equality criterion of \cref{cor:r5slope} holds, the width at
two satisfies
\[
 m_1+n m_0\le
 \min_c\left(g_c+2\sum_i q_c(\{i\})\mu_{\{i\}}D_i\right)-d.
\]
\end{corollary}
\begin{proof}
For a positive order $b=vp+u$, $v\ge0$ and $1\le u\le p$, the cost
is $v(p-1)+\min(u,p-1)$. Summing $X^{\kappa_p(b)}$ over these pairs
gives the argument of $P_c$ in \eqref{eq:polegenerating}.
Multiplication over the support and passage to cumulative counts
give the formula. At two the argument becomes $2X/(1-X)$.
The last bound follows from the degree formula in
\cref{cor:r5slope} and $\deg\mathcal H\le\min_c r_{c,1}$.
\end{proof}

\begin{example}\label{ex:nonred}
Over $\FF_2$ take directions $(1,0),(1,2),(0,1)$, polynomials
\[
 F_1(Y)=F_3(Y)=(1+Y)^2,\qquad F_2(Y)=1+Y+Y^2,
\]
and trivial shifts $\beta=0$, $\theta_i=1$. Here $\mu_{\{1,2\}}=2$,
two rows are nonreduced and one is nonsplit. The only dependent
set is the triple. The first and third equations force both torus
coordinates to be one, where the second polynomial is nonzero.
The projected interval counts are $5,5,3$ by determinants.
The zonotope has area $16$ by adding the segments in turn and
boundary count $12$, hence $11$ interior points by Pick's theorem.
Thus
\[
 P(X)=11+26X+16X^2,\qquad r_s=11+52s+64\binom{s}{2}.
\]
If the second polynomial is also changed to $(1+Y)^2$, the three
equations have a common point. The final argument in the proof of
\cref{thm:nilarr} rules out a simultaneous integral basis.
\end{example}

\subsection{The common size of the minors around the cycle}
\label{sec:rationalslope}
We now combine all copies before rescaling. This gives strict
improvements when their first nonempty boxes occur at different
costs.

\begin{proof}[Proof of \cref{thm:commonminor}]
The increments $\xi_k$ are nondecreasing and tend to infinity since
each list has finite multiplicities. The maximum defining $B(x)$
is attained precisely for $d_-(x)\le k\le d_+(x)$, including the
possibility that the only such index is zero. The valuation
of the rescaled coefficient is bounded below by
\begin{equation}\label{eq:combined}
 \delta_x(k)=B(x)+\mathcal S(k)-axk\ge0
\end{equation}
by \eqref{eq:sepval}. This proves integrality and the assertion
about the support. At an integer $j$ we have
\[
 B(j)=\max_k\sum_c(jk-\eta_c(k))
 \le \sum_c\max_k(jk-\eta_c(k))
 =\sum_c\sum_{s<j}r_{c,s}=B_j^* .
\]

For clarity we give a finite cutoff rule. Set
$\xi_{c,k}=\eta_c(k)-\eta_c(k-1)$ for $k\ge1$ and $\xi_{c,0}=0$.
With $d=d_+(x)$ take $s_c=\xi_{c,d}$. In the uncapped estimate of
\cref{thm:allcost} the error after scaling has valuation at least
\begin{equation}\label{eq:combinederror}
 \delta_x(k)+\min_c(s_c+1-\xi_{c,k}).
\end{equation}
This is at least one through degree $d$. For $k>d$ one may simply
set the reduced coefficients to zero. In fact the same finite
determinant has zero reduction above $d$. To see this, note that
its own coefficients satisfy the lower bound $\mathcal S(k)$
before scaling. For $k$ greater than the smallest matrix dimension
they vanish. For smaller $k$ all $\xi_{c,k}\le s_c$, so the claim
follows from \eqref{eq:sepval} and the uncapped error estimate.

By the product in \cref{cor:r5slope}, the multiplicity at normalised
slope $\nu$ in $\mathcal E_Q$ is $e_\nu$. Indeed only finitely many
shifts can have a divisor on a fixed closed disc, since all the
reciprocal roots and poles of $R$ are integral. The remaining
product converges there to an invertible analytic function.
As $\mathcal E_Q$ is entire, $e_\nu\ge0$. Equivalently, for each
individual reciprocal root one cancels equal factors first and
there are no remaining poles. On substituting $T=p^{-ax}Z$ extract
$-\alpha p^{-ax}$ from each factor $1-\alpha T$ of slope $\nu<x$.
Its remaining factor reduces to $Z$. Factors at slope $x$ are
linear with unit leading coefficient and all higher factors reduce
to one. The product after extraction thus has a unit coefficient
and reduces to a polynomial of order $\sum_{\nu<x}e_\nu$ and degree
$\sum_{\nu\le x}e_\nu$. The total scalar, including $p^{B(x)}$, has
valuation
\[
 B(x)-a\sum_{\nu<x}e_\nu(x-\nu).
\]
Integrality forces this valuation to be nonnegative, and the
reduction is nonzero exactly at equality.

Finally $\xi_1=\sum_c h_c=h$. Thus $\mathcal S(k)\ge hk$ and
$\mathcal E_Q$ has no zeros on $|T|_p<p^h$, since its constant
term dominates there. The inversion \eqref{eq:rinvert} excludes
zeros and poles of $R$ on the same disc. Its logarithmic derivative
expresses $C_r$ as a signed sum of $r$th powers of the reciprocal
roots and poles, giving $\vp(C_r)\ge rh$.
\end{proof}

\begin{corollary}[Several digits after rescaling]\label{cor:moreprecision}
For $L\ge1$ integral, put
$K=\max\{k\ge0:\delta_x(k)<L\}$. Any nonnegative cutoffs satisfying
\[
 s_c\ge \left\lceil L-\delta_x(k)+\xi_{c,k}\right\rceil-1
       \quad(1\le k\le K)
\]
give the rescaled series modulo $p^L$ in every degree, by the
uncapped matrices of \cref{thm:allcost}. Only degrees through $K$
are needed.
\end{corollary}
\begin{proof}
Since $\xi_k\to\infty$ and $\min_k\delta_x(k)=0$, the maximum is
finite and defined. Through degree $K$ use \eqref{eq:combinederror}.
Beyond it use \eqref{eq:combined} for both series, by the same
matrix coefficient argument as in the preceding proof.
\end{proof}

\subsection{A sharp family of face sums}
Here the precision gain holds in every dimension and at every
extension degree. The lower bound uses only the Newton segments.
We include a direct Jacobi sum calculation of equality to distinguish
this assertion from an estimate for a finite range of primes.

\begin{corollary}\label{cor:hermitian}
Let $Q=p^2$ and take $n$ factors $F_i(x_i)$ in separate coordinates,
of degrees $d_i\ge3$ dividing $p+1$ with nonzero end coefficients
over $\FF_Q$. Take $\beta=0$ and $\theta_i=1-1/d_i$.
All reciprocal roots and poles of $R$ have normalised slope at
least $n/2$. In particular $\vp(C_r)\ge nr$. For the specialisation
$F_i(Y)=1-Y^{d_i}$ one has
\begin{equation}\label{eq:sharpjacobi}
 C_r=\prod_{i=1}^n\bigl(2p^{2r}+(d_i-2)(-p)^r\bigr),\qquad
 \vp(C_r)=nr\quad(r\ge1).
\end{equation}
For $n\ge2$ the bound $B(1)=0$ holds for all these polynomials,
while $B_1^*=\prod_i(d_i-2)>0$.
\end{corollary}
\begin{proof}
The second copy has weights $1/d_i$ since $p\equiv-1\bmod d_i$.
The first interior box has $\prod_i(d_i-2)$ points at zero cost.
In the second copy each interval initially has length one with
integer endpoints. Every direction must acquire positive order
before the interior contains a lattice point, and order one in
each suffices. Consequently $h_0=0$, $h_1=n$, and the slope and
divisibility claims follow from \cref{thm:commonminor}. For $n\ge2$,
$\mathcal S(k)\ge nk\ge2k$, proving $B(1)=0$.

For the specialisation the faces are products, so their signed
sum factors into one-dimensional sums. Fix one degree $d$ and
write $q=p^{2r}$. The character
$\chi_r(u)=[u]^{(q-1)(1-1/d)}$ has order $d$ and is the lift
of $\chi=\chi_1$ by the norm. In particular it is trivial on
$\FF_p^\times$. Its value at $-1$ is one. The two vertices of
the segment contribute $2(q-1)$. For the open segment the
quantity to subtract is
\[
 \sum_{y\in\FF_q^\times}\chi_r(1-y^d)
   =\sum_{j=0}^{d-1} J_r(\chi^j,\chi),
 \qquad
 J_r(\rho,\chi)=\sum_{u\in\FF_q}\rho_r(u)\chi_r(1-u).
\]
Here $\rho_r$ denotes the norm lift of $\rho$, and every character,
including the trivial one, is extended by zero. The identity follows
by counting $d$th roots of nonzero elements. The terms $j=0,d-1$
are both $-1$, by summing a nontrivial character and, respectively,
using the substitution $(1-u)/u$.

For the remaining terms put $\rho=\chi^j$. The three characters
$\rho,\chi,\rho\chi$ are nontrivial and trivial on $\FF_p^\times$.
To compute $J_1$, let $\rho',\chi'$ be the resulting characters on
$\mu_{p+1}$ via $u\mapsto u^{p-1}$. The $p-2$ terms in
$\FF_p\setminus\{0,1\}$ contribute one each. Outside $\FF_p$ the map
\[
 u\longmapsto (v,w)=(u^{p-1},(1-u)^{p-1})
\]
is a bijection onto ordered pairs of distinct elements of
$\mu_{p+1}\setminus\{1\}$. Indeed $u^p=vu$ and
$1-u^p=w(1-u)$ give $u=(1-w)/(v-w)$, and taking its $p$th power
using $v^p=v^{-1}$ and $w^p=w^{-1}$ verifies the converse.
The sum over these pairs is
$(-1)(-1)-(-1)=2$ by orthogonality applied also on the diagonal.
Thus $J_1(\rho,\chi)=p$.

For completeness the Jacobi sum lifting identity here follows by
a short Euler product. Weight a monic polynomial $G$ of degree $b$
over $\FF_Q$ by
$\rho((-1)^bG(0))\chi(G(1))$. This weight is multiplicative.
Its degree-one sum is $J_1$, and the sum at every degree at least
two vanishes since the two evaluations are independent uniform
elements of the field. For an irreducible polynomial of degree $e$
its weight is the product of the two norm characters on a root and
its complement. Taking logarithms of the Euler product therefore
gives
\[
 \log(1+J_1 T)=\sum_{r\ge1}J_r T^r/r.
\]
Indeed a degree-$e$ irreducible contributes its $e$ roots for
$e\mid r$, with weight raised to $r/e$. Hence
$J_r=(-1)^{r-1}p^r$. Subtracting the segment sum from the vertex
contribution gives $2p^{2r}+(d-2)(-p)^r$. Since $1\le d-2\le p-1$,
this has valuation exactly $r$, including at two.
\end{proof}

\section*{Open question}
\begin{question}
With the complementary trace and the quadratic signs given, can
one recover $P_p$ uniformly at all good $p\ge11$ using fewer
positive levels than in \cref{thm:fourlevels}? The proof there
supplies sufficient precision. The optimality statement of
\cref{prop:optimalcost} concerns scalar rescaling of individual
terms and does not give a lower bound for this recovery problem.
\end{question}

\section{Code and reproducibility}\label{sec:code}
The reproducibility supplement \cite{CodeZenodo} has the reserved
Zenodo DOI \href{https://doi.org/10.5281/zenodo.25883859}{10.5281/zenodo.25883859}. The DOI becomes
active upon publication of the deposit.
\par\smallskip
Device programs and recorded outputs accompany the host checks.
The device logs document earlier runs. Rechecking a summary does
not repeat the enumeration that produced it.
The accompanying archive includes the sources, data and run logs. The programs use
Python~3 (including \texttt{numpy}, \texttt{scipy}, \texttt{sympy},
\texttt{numba}, \texttt{gmpy2} and \texttt{python-flint}), C\texttt{++}17
and CUDA. The general theorems are proved independently
of the finite calculations below.
The tests for \cref{thm:highmain} are in \file{higher_check.py} and \file{collapse.py}.
The program \file{higher_check.py} compares the filtered matrices with
independent counts on all faces of intervals, using three cutoffs for each
of 292 sets of Kummer data over $\FF_4$ and $\FF_9$. To form the reference
coefficients by Newton recursion it carries $\vp(K!)$ extra digits through
degree $K$. The tests extend through $K=4$ and $K=3$ respectively,
thus covering degrees divisible by the characteristic.
The program \file{collapse.py} obtains $J$ by subtracting
$\det(1-ZB)$ from $\det(1-Z(B+er))$ over the prime field. It checks
\cref{cor:r5collapse} through degree 65 at 21 primes with the stored first
five normalised digits. At $2693$ the additional coefficient of degree six
is $2521$. The two characteristic polynomials share the matrix inputs of
the original calculation.

The additional checks for \cref{sec:sharp} are in \file{verify.py} and \file{jacobi.py}.
The program \file{verify.py} checks $4\,032\,083$ one-factor transitions
and the $27$ boxes with each order at most two in \cref{ex:nonred}.
For cutoffs zero through four, clearing denominators in the full
spaces gives ranks $11,63,179,359,603$ over $\FF_2$, also obtained
from the proposed basis. For the dependent triple that construction
has rank $49$ out of $53$ at orders $(1,1,1)$.
The program \file{jacobi.py} compares \eqref{eq:sharpjacobi} with
direct finite field sums in $43$ cases, computing in the cyclotomic
ring. It also tests \cref{thm:commonminor} at $466$ choices of
series and rational slope. The $48$ rational series through degree
$36$ in the latter test use the closed formula for the counts.

A larger sample selected by an arithmetic sieve compares both ways of computing the characteristic polynomial in \cref{cor:r5collapse}.
Of $365$ polynomials, $362$ have degree nine, two have degree eight and
the one at $2693$ has degree six. The degrees of all $365$ were found
by subtracting the two complete characteristic determinants.
The selection was made for the arithmetic application. No sampling
claim about the distribution of these degrees is intended.

The additional programs for \cref{thm:digit} are in
the computational supplement. The CUDA program constructs convolutions of the two linear
factors of each row and sums along diagonal cosets. Its input consists of
the primes generated by PrimeLabCUDA. The independent program \file{slopes.py}
uses polynomial powering over $\ZZ/p^2$, with representatives of the
parameters first chosen modulo $p$. Consequently its intermediate
moments can differ from those using the rational lifts. By \cref{lem:r4int,thm:lower}
the final five digits are independent of this choice. The program
\file{replay.py} with \file{--all} compares these digits for every prime.
The standalone check \file{digits_direct.cpp} interpolates determinants
at $2693$, avoiding the Newton recursion for $B$.
\subsection{Tests of successive and four-level recovery}
The programs for these tests are in the computational supplement. The script
\file{adaptive.py} checks fourteen interval cases in characteristics
$2,3,5,7$, including reductions with vanishing endpoint coefficients
and examples with a pole. It forms the filtered determinant, lifts
successive traces and recovers the reduced rational function. At these
four primes the new sufficient matrix sizes for the quadratic examples
are $13,7,5,5$, respectively.

For the fibre $\lift$ the program \file{blocks.cpp} computes
\eqref{eq:fourblocks} by cyclic products and a separate diagonal sum
for the first trace. In column $j$ one may work modulo
$p^{5-\max(0,j-1)}$ before dividing the positive rows by $p$.
Indeed each occurrence in a product of length at least two is
multiplied by an entry from row $j$ at a different position.
In a path the same argument includes the final column $b_0$.
The first trace is always evaluated at full precision.

The CUDA program \file{dual.cu} constructs the univariate inputs
by binomial recurrences and computes two determinants, using
\[
  p\det(1-(Z/p)A_4)=\det(1-ZN)+(p-1)\det(1-ZC_0),
  \qquad N=\begin{pmatrix}a_0&r_0\\b_0&C_0\end{pmatrix}.
\]
This is another consequence of Schur complementation. The two
programs give the same five residues at each of the $50$ primes from
$11$ through $251$. The common lifting program \file{restore.py}
reproduces all ten previously tabulated local factors through $43$
in this range and agrees in the first normalised digit of each of
$c_1,\ldots,c_5$ with the earlier calculation throughout the sample.

For example at $p=47$, writing $X^{10}P_p(1/X)=X^5R_p(X+p^3/X)$,
one obtains
\[
 \begin{aligned}
 R_{47}(Y)={}&Y^5-60Y^4-473760Y^3+26861440Y^2\\
              &+39735138560Y-314797980672 .
 \end{aligned}
\]
Its reduction modulo $139$ has degrees $1,4$. In particular there
is no quadratic factor over $\QQ_{139}$.
The script \file{verify_weights.py} independently checks the first
trace by a multiplicative convolution over $\FF_p$, verifies
the five residues by rational arithmetic from the recovered traces,
and uses Sturm sequences to check that all roots of $R_p$ lie in
$(-2p\sqrt p,2p\sqrt p)$, with repeated roots treated by taking
the squarefree part. These tests rely on the geometric inputs of
\cref{ss:inputs} for the interpretation as local factors of $W$.

\subsection{Computing with principal parts}\label{ss:polescode}
The script \file{general/poles.py} uses \cref{cor:smallfour} directly
over $\ZZ/p^{s+1}\ZZ$ for $s=1,4$. For one row, set $f=(1-az)(1-bz)$,
$d=(p-1)/2$. Denote its input by $v=1$ or
$v=(1-\lambda z)^{-l}$, $1\le l\le s$. Since $d\ge s$, the polynomials
\[
 P_e(z)=v f^d\binom{-1/2}{e}(f^p-f(z^p))^e,\qquad 0\le e\le s,
\]
have degree at most $p-1+2pe$. For each $0\le j<p$ expand
\[
 \sum_{e=0}^s\frac{\sum_{k=0}^{2e}[z^{pk+j}]P_e(z)\,z^k}{f(z)^e}
\]
in the constant and the two sets of principal parts. This is an
integral change of basis since $a,b,a-b$ are units. The same $j$ is
used in the four rows and their products summed over $j$. Indeed
divisibility in the quotient by the diagonal means precisely equality
of the four residues, and after division the common diagonal disappears.
All terms with $\sum e_i>s$ vanish at the working precision. The only
extra products beyond the proper supports for $s=4$ have a simple pole
in every row. For $y_i=(1-\lambda_i z_i)^{-1}$ remove them by
\[
 (1-\textstyle\prod_i\lambda_i)\prod_i y_i
     =\sum_{S\subsetneq\{1,2,3,4\}}(-1)^{5-|S|}\prod_{i\in S}y_i ,
\]
obtained by expanding $\prod_i(y_i-1)$. Its leading scalar is a unit.

The computation checks divisibility of each row by $p$ to its total
order. Divide each positive-order row by $p$ once and apply the two
determinants above modulo $p^s$. Newton identities use only the units
$1,\ldots,5$. For the specified fibre all five scaled residues agree
modulo $p^4$ with the common-level calculation at each of the twelve
primes from $11$ to $53$. The order-one calculation agrees with their
first digits independently. These comparisons are made before lifting
the traces and therefore test the determinants independently of the
identification of the geometric summand.

For the larger sample \file{buildrows.py} forms five polynomials
$f^{d-4}(f^p-f(z^p))^e$ per row. The program \file{principal.cpp}
multiplies their coefficient windows by those of the degree-at-most-eight
polynomial $f^4v$, and performs the same changes of basis. It extracts
the powers of $p$ in each univariate output before contracting pairs of
rows. In the two scaled matrices an index of total order $i$ costs
$\max(i-1,0)$. Except in the first trace, any pair of visited indices
whose costs sum to at least four contributes zero modulo $p^4$. The same
test therefore applies to the endpoints of a partial matrix product
used inside a longer trace. For $p\le997$ the univariate contractions
are bounded by $9p^{10}$ and the trace sums by $305^2p^8$, both below
$2^{128}$. The resulting five coefficients at each of the $164$ primes
from $11$ through $997$ are compared with the CUDA output in
\file{fields/dual.txt}. The comparison uses all $820$ entries, with
no arithmetic lifting in either side of this check.

\section*{Preparation and reproducibility}
OpenAI ChatGPT and Codex assisted with mathematical development,
drafting, computational tests and review. The accompanying archive
separates finite computations from proof dependencies. These arguments
have not been formally verified.


\begin{thebibliography}{999}
\raggedright
\bibitem{digitHarvey} D.~Harvey, \emph{Computing zeta functions of arithmetic schemes},
\extlink{https://arxiv.org/abs/1402.3439}{arXiv:1402.3439}.

\bibitem{digitKyng} M.~Kyng, \emph{Computing zeta functions of algebraic curves using
Harvey's trace formula}, Res. Number Theory \textbf{8} (2022), article 100.
\extlink{https://doi.org/10.1007/s40993-022-00398-7}{doi:10.1007/s40993-022-00398-7}.

\bibitem{BV1}
F.~Beukers and M.~Vlasenko, \emph{Dwork crystals I}, Int. Math. Res. Not. IMRN \textbf{2021}, 8807--8844.
\extlink{https://doi.org/10.1093/imrn/rnaa119}{doi:10.1093/imrn/rnaa119}

\bibitem{SL8}
S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c, \emph{Cyclic hyperplane periods, their Hodge numbers and the
differential rank of products of trinomial coefficients}, Hexagon preprint 2612.10034, 2026.
\extlink{https://hexagonmath.org/pdf/2612.10034v1}{hexagonmath.org/pdf/2612.10034v1}

\bibitem{SL9}
S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c, \emph{Boundary terms and Frobenius traces for cyclic hyperplane
arrangements}, Hexagon preprint 2612.10033, 2026.
\extlink{https://hexagonmath.org/pdf/2612.10033v1}{hexagonmath.org/pdf/2612.10033v1}

\bibitem{SL10}
S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c, \emph{Reciprocal hyperplane periods and the elliptic factor of a
double octic}, Hexagon preprint 2612.10036, 2026.
\extlink{https://hexagonmath.org/pdf/2612.10036v1}{hexagonmath.org/pdf/2612.10036v1}

\bibitem{KummerTrace}
The Stacks Project Authors, \emph{The Trace Formula}, cohomological
interpretation for adic sheaves, \extlink{https://stacks.math.columbia.edu/tag/03UY}{Tag 03UY}.

\bibitem{R5DE}
P.~Deligne and H.~Esnault, Appendix to H.~Esnault,
\emph{Deligne's integrality theorem in unequal characteristic and
rational points over finite fields}, Ann. of Math. (2)
\textbf{164} (2006), 715--730.
\extlink{https://arxiv.org/abs/math/0405318}{arXiv:math/0405318}.

\bibitem{DelignePurity}
P.~Deligne, \emph{La conjecture de Weil, I},
Publ. Math. IH\'ES \textbf{43} (1974), 273--307.
\extlink{https://www.numdam.org/item/PMIHES_1974__43__273_0/}{Numdam}.

\bibitem{KatzMessing}
N.~M.~Katz and W.~Messing, \emph{Some consequences of the Riemann hypothesis for varieties over finite
fields}, Invent. Math. \textbf{23} (1974), 73--77.
\extlink{https://doi.org/10.1007/BF01405203}{doi:10.1007/BF01405203}.

\bibitem{Tsuji}
T.~Tsuji, \emph{$p$-adic \'etale cohomology and crystalline cohomology in the semi-stable reduction case},
Invent. Math. \textbf{137} (1999), 233--411.
\extlink{https://doi.org/10.1007/s002220050330}{doi:10.1007/s002220050330}.

\bibitem{FontaineWA}
J.-M.~Fontaine, \emph{Expos\'e III. Repr\'esentations $p$-adiques semi-stables},
Ast\'erisque \textbf{223} (1994), 113--184.
\extlink{https://www.numdam.org/item/AST_1994__223__113_0.pdf}{Numdam}.

\bibitem{R5bKed}
K.~S.~Kedlaya, \emph{Getting precise about precision}, Oxford,
19 March 2010, slide~11.
\extlink{https://kskedlaya.org/slides/oxford2010.pdf}{Lecture slides}.
\bibitem{CodeZenodo}
S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c,
\emph{Reproducibility supplement to ``Finite Cartier determinants and exact reconstruction of character sums''},
software and verification materials, Zenodo, reserved DOI
\href{https://doi.org/10.5281/zenodo.25883859}{10.5281/zenodo.25883859}.
\end{thebibliography}
\end{document}